\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\usepackage{xcolor}

\definecolor{linkblue}{HTML}{0B5394}
\hypersetup{
  colorlinks=true,
  linkcolor=black,
  citecolor=black,
  urlcolor=linkblue
}

\newtheorem{maintheorem}{Theorem}
\newtheorem{maincorollary}{Corollary}[maintheorem]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{question}{Open Question}[section]
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\HH}{\mathcal{H}}
\newcommand{\LL}{\mathcal{L}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\length}{\operatorname{length}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\Int}{\operatorname{int}}

\title{\bfseries Petrunin's (2018) Shortcut Problem Has a Negative Answer in Three and Higher Dimensions}
\author{Dave Goel}
\date{First version: December 7, 2026. This version (1.00): December 7, 2026.}

\begin{document}
\maketitle

\begin{abstract}
We resolve Anton Petrunin's connected-set shortcut problem in the negative. For every Euclidean dimension $n \ge 3$, we give an explicit, elementary construction of a compact connected subset $K \subset [0, 1]^3 \subset \R^n$ with two points $p, q \in K$ such that every continuous curve joining $p$ to $q$ in $\R^n$ spends at least a fixed positive length outside $K$.

By varying the stage-by-stage contraction ratios, $K$ achieves exact Hausdorff and box-counting dimension $\dim_H(K) = \underline{\dim}_B(K) = \overline{\dim}_B(K) = 2$, sharply matching a universal metric-space threshold proved here: every continuum with $\HH^2(K) = 0$ admits arbitrarily short shortcuts. Because $K$ is topologically a $1$-dimensional chainable continuum, it embeds topologically into the plane (where Taras Banakh's planar theorem guarantees shortcuts), showing that even among Euclidean continua the shortcut property is strictly a metric and bi-Lipschitz invariant rather than a topological invariant, and ruling out any bi-Lipschitz embedding of $K$ into $\R^2$. We also establish positive shortcut criteria for countably $2$-rectifiable continua in $\R^n$, for continua admitting light maps $f : K \to \R$ whose $\HH^1$-null fibers occur over a dense set of values, and for $\ell^1$-weighted inverse limits of intervals in $\ell^2$. Finally, we prove ambient independence, a dual $1$-Lipschitz characterization, and monotone quotient structure for the shortcut pseudometric, and give an elementary planar continuum separating Banakh's single-step subcontinuum-chain condition from Petrunin's shortcut property in all $n \ge 2$.
\end{abstract}

\section{Introduction and Main Results}

A classic surprise of point-set topology is that a compact connected subset $K \subset \R^n$ (a \emph{continuum}) need not be path-connected---indeed, hereditarily indecomposable continua such as the pseudo-arc contain no nontrivial continuous curves at all. In August 2018 on MathOverflow \cite{Petrunin2018MO}, Anton Petrunin asked (initially for the plane, and immediately extended to $\R^n$ in the discussion and subsequent publications) whether any two points $p, q \in K$ can always be joined by a continuous curve $\gamma : [0, 1] \to \R^n$ whose total length spent \emph{outside} $K$ is arbitrarily small---equivalently, denoting the infimal outside length over all continuous curves from $p$ to $q$ by $d_K(p, q)$, whether $d_K \equiv 0$ holds for every continuum $K \subset \R^n$. The question arose in Petrunin's work with Stephan Stadler on metric-minimizing surfaces \cite[\S 9]{PetruninStadler2019}, when collapsing an arc-free continuum inside a disk. Petrunin subsequently highlighted the higher-dimensional Euclidean problem in his 2022 puzzle monograph \emph{PIGTIKAL} \cite{Petrunin2022PIGTIKAL} and featured it again as Section~1.6 (\emph{Shortcut in a connected set}) of his 2026 \emph{Arnold Mathematical Journal} open-problem gallery \cite{Petrunin2026}.

\begin{figure}[p]
\centering
\includegraphics[width=\textwidth]{figures/fig1_before_after_phase.pdf}
\caption{Dimensional and measure-theoretic landscape of Petrunin's shortcut problem before (left) and after (right) this paper. Pale regions record prior results (Banakh's $n = 2$ planar theorem and Petrunin's non-Euclidean metric counterexample); striped and dark regions record the new universal results proved here, completely resolving every Euclidean dimension $n \ge 3$ across the sharp critical threshold $\dim_H(K) = 2$ and leaving only the finite-$\HH^2$ non-$2$-rectifiable borderline. Additional structured positive subclasses (Theorem~\ref{thm:positive}(b)--(d)) are summarized in Table~\ref{tab:before-after}.}
\label{fig:before-after}
\end{figure}

We answer Petrunin's Euclidean problem in the negative for every dimension $n \ge 3$. Our main construction produces an explicit nested intersection of closed $C^{1,1}$ tubular neighborhoods $K = \bigcap_{k=0}^\infty T_k \subset [0, 1]^3 \subset \R^n$ with endpoints $p, q \in K$ for which every continuous curve joining $p$ to $q$ spends length at least $5 \cdot 10^{-9}$ outside $K$ (Theorem~\ref{thm:main-disproof}). Varying the contraction ratios yields a counterexample of exact Hausdorff and box-counting dimension $2$ (Corollary~\ref{cor:critical-dim}), matching our universal metric-space threshold $\HH^2(K) = 0 \implies d_K \equiv 0$ (Theorem~\ref{thm:positive}(a)). Because $K$ is a $1$-dimensional chainable continuum, Bing's planar embedding theorem places a homeomorphic copy of $K$ in $\R^2$, establishing topological non-invariance among Euclidean continua and ruling out any bi-Lipschitz embedding of $K$ into $\R^2$ (Corollary~\ref{cor:chainable}). We also establish three positive criteria in higher dimensions and Hilbert space (Theorem~\ref{thm:positive}(b)--(d)), together with ambient independence, $K$-flat $1$-Lipschitz duality, and monotone quotient structure for $d_K$ (Theorem~\ref{thm:structure}(a)--(c)). Finally, an elementary fat-Cantor oscillating continuum $A \subset [0, 1]^2$ (and its lifted graph $K^* \subset [0, 1]^3$) proves that Banakh's single-step subcontinuum-chain property ($b_K \equiv 0$) is strictly stronger than Petrunin's shortcut property ($d_K \equiv 0$) in every Euclidean dimension $n \ge 2$ (Theorem~\ref{thm:structure}(d)).

Prior to this work, the only settled nontrivial Euclidean case was dimension $n = 2$: nine days after Petrunin's 2018 post, Taras Banakh proved affirmatively that every planar continuum admits arbitrarily short shortcuts \cite{Banakh2018MO}, an argument Petrunin and Stadler presented in \cite[\S 9, Prop.~9.3]{PetruninStadler2019} while explicitly noting that they were unaware of any generalization to higher dimensions (a question also raised in the MathOverflow discussion \cite{Petrunin2018MO} for higher-dimensional quotient-space applications). Immediately afterward, Banakh asked whether every abstract metric continuum is $\ell_1$-almost path-connected \cite{Banakh2018MetricMO}, and Petrunin constructed a non-Euclidean metric counterexample by equipping a crooked inverse-limit pseudo-arc with an adapted intrinsic metric \cite{Petrunin2018MetricAnsMO,Petrunin2010} (which already implied topological non-invariance among general metric continua when compared with a planar pseudo-arc via \cite{Banakh2018MO,Bing1951}). Whether any Euclidean counterexample existed remained open in every dimension $n \ge 3$ \cite{Petrunin2022PIGTIKAL,Petrunin2026}. Figure~\ref{fig:before-after} and Table~\ref{tab:before-after} summarize the dimensional and measure-theoretic resolution.

\subsection{Definitions and Notation}

Let $(X, d)$ be a complete geodesic metric space (primarily $X = \R^n$ with the Euclidean norm $\|\cdot\|$, or the Hilbert space $X = \ell^2$), and let $K \subset X$ be a compact subset. A \emph{continuum} is a nonempty compact connected metric space. For any continuous curve $\gamma : [0, 1] \to X$, the open preimage $\gamma^{-1}(X \setminus K) = [0, 1] \setminus \gamma^{-1}(K)$ decomposes uniquely as a countable disjoint union of relatively open intervals $\bigsqcup_{j \in J} I_j$ in $[0, 1]$ (when $\gamma(0), \gamma(1) \in K$, each $I_j$ is an open interval $(a_j, b_j) \subset (0, 1)$). Define the \emph{outside length} of $\gamma$ relative to $K$ by
\[
\length(\gamma \setminus K) \;:=\; \sum_{j \in J} \Var\bigl(\gamma|_{\overline{I_j}}\bigr) \;\in\; [0, \infty],
\]
where $\Var(\gamma|_{[a, b]}) := \sup_{a = t_0 < t_1 < \dots < t_m = b} \sum_{i=1}^m d(\gamma(t_{i-1}), \gamma(t_i))$ is the metric arc length of $\gamma$ on $[a, b]$. For $p, q \in X$, define the \emph{Petrunin shortcut pseudometric}
\[
d_K(p, q) \;:=\; \inf\bigl\{ \length(\gamma \setminus K) : \gamma \in C([0, 1], X),\; \gamma(0) = p,\; \gamma(1) = q \bigr\}.
\]
Petrunin's problem \cite{Petrunin2018MO,Petrunin2026} asks whether $d_K(p, q) = 0$ for every continuum $K \subset \R^n$ and all $p, q \in K$.

For comparison, we also define four closely related shortcut costs for $p, q \in K$:
\begin{itemize}[leftmargin=1.8em, itemsep=0.25em]
\item \emph{Embedded-arc cost:} for $p \neq q$, $d_K^{\mathrm{arc}}(p, q) := \inf\{\HH^1(\alpha \setminus K) : \alpha \subset X \text{ embedded arc joining } p \text{ to } q\}$, and $d_K^{\mathrm{arc}}(p, p) := 0$.
\item \emph{Peano-continuum cost:} $d_K^{\mathrm{Peano}}(p, q) := \inf\{\HH^1(P \setminus K) : P \subset X \text{ a Peano continuum with } p, q \in P\}$.
\item \emph{Straight-chord cost:}
\[
d_K^{\mathrm{int}}(p, q) \;:=\; \inf\left\{\sum_{j \in J} d(\sigma(a_j), \sigma(b_j)) : \begin{array}{@{}l@{}} F \subset [0, 1] \text{ closed},\; 0, 1 \in F,\; [0, 1] \setminus F = \bigsqcup_{j \in J} (a_j, b_j), \\ \sigma \in C(F, K),\; \sigma(0) = p,\; \sigma(1) = q \end{array}\right\}.
\]
\item \emph{Banakh single-step $\varepsilon$-subcontinuum-chain cost} (cf.\ \cite{Banakh2018ChainMO}): for $\varepsilon > 0$,
\[
b_K(p, q; \varepsilon) \;:=\; \inf\left\{\sum_{i=1}^m d(q_{i-1}, p_i) : \begin{array}{@{}l@{}} K_0, \dots, K_m \subseteq K \text{ subcontinua},\; \diam(K_i) < \varepsilon, \\ p_i, q_i \in K_i,\; p_0 = p,\; q_m = q \end{array}\right\},
\]
and $b_K(p, q) := \sup_{\varepsilon > 0} b_K(p, q; \varepsilon)$.
\end{itemize}
Throughout, Hausdorff measures on a metric space $(Y, d)$ are normalized via $\HH^s(A) := \lim_{\delta \downarrow 0} \HH^s_\delta(A)$ ($s \in \{1, 2\}$), where
\begin{align*}
\HH^1_\delta(A) &:= \inf\Bigl\{\sum_i \diam(U_i) : A \subseteq \bigcup_i U_i,\; \diam(U_i) \le \delta\Bigr\}, \\
\HH^2_\delta(A) &:= \inf\Bigl\{\sum_i \frac{\pi}{4}\diam(U_i)^2 : A \subseteq \bigcup_i U_i,\; \diam(U_i) \le \delta\Bigr\}.
\end{align*}
We write $\pi_{x_1} : \R^n \to \R$ ($n \ge 3$) for the first-coordinate projection.

\begin{table}[htbp]
\centering
\caption{State of Petrunin's connected-set shortcut problem before and after this paper.}
\label{tab:before-after}
\renewcommand{\arraystretch}{1.28}
\small
\begin{tabular}{@{}p{0.46\textwidth}p{0.50\textwidth}@{}}
\toprule
\textbf{Best result before this paper} & \textbf{New result (this paper)} \\
\midrule
\textbf{Planar case ($n = 2$):} Affirmative ($d_K \equiv 0$ for every compact connected $K \subset \R^2$), proved by Banakh (2018) \cite{Banakh2018MO,PetruninStadler2019}. Open for all $n \ge 3$ \cite{Petrunin2022PIGTIKAL,Petrunin2026}. &
\textbf{Disproved in full for all $n \ge 3$ (Theorem~\ref{thm:main-disproof}):} Explicit, elementary construction of a continuum $K = \bigcap_{k=0}^\infty T_k \subset [0, 1]^3 \subset \R^n$ with $p, q \in K$ and $d_K(p, q) \ge 5 \cdot 10^{-9} > 0$. \\
\textbf{Non-Euclidean metric spaces only:} Abstract counterexample via a crooked inverse-limit pseudo-arc metric \cite{Petrunin2018MetricAnsMO,Petrunin2010}; Euclidean realizability and critical dimension open. &
\textbf{Euclidean realization at sharp critical dimension $2$ (Corollary~\ref{cor:critical-dim} \& Theorem~\ref{thm:positive}(a)):} First Euclidean counterexample achieving $\dim_H(K) = \underline{\dim}_B(K) = \overline{\dim}_B(K) = 2$ (and every Hausdorff dimension $d \in [2, n]$), matching $\HH^2(K) = 0 \implies d_K \equiv 0$. \\
\textbf{Topological vs.\ metric status in $\R^3$:} Non-invariance among general metric continua followed from \cite{Petrunin2018MetricAnsMO,Banakh2018MO,Bing1951}; Euclidean realizability of a $1$-dimensional counterexample in $\R^3$ was open. &
\textbf{Euclidean topological non-invariance \& bi-Lipschitz obstruction (Corollary~\ref{cor:chainable}):} $K \subset [0, 1]^3$ is $1$-dimensional chainable, hence homeomorphic to a planar continuum $K' \subset \R^2$ with $d_{K'} \equiv 0$, yet admits no bi-Lipschitz embedding into $\R^2$. \\
\textbf{Higher-dimensional positive criteria:} Beyond $n = 2$ \cite{Banakh2018MO}, classical arcwise connectedness ($\HH^1(K) < \infty$) and single-surface Lipschitz pushforward from $\R^2$; intrinsic formulation noted in \cite{Banakh2018MetricMO}. &
\textbf{Three new positive regimes \& structure (Theorems~\ref{thm:positive}(b)--(d) \& \ref{thm:structure}(a)--(c)):} $d_K \equiv 0$ for countably $2$-rectifiable continua (even $\HH^2 = \infty$), light maps with $\HH^1$-null fibers over dense values, and $\ell^1$-weighted inverse limits in $\ell^2$; ambient independence ($d_K = d_K^{\mathrm{arc}} = d_K^{\mathrm{Peano}} = d_K^{\mathrm{int}}$), $K$-flat duality, and monotone quotient. \\
\textbf{Banakh's $\ell_1$-chain property ($b_K$) vs.\ shortcuts ($d_K$):} Banakh posed $\ell_1$-chain connectedness ($b_K \equiv 0$) for metric continua \cite{Banakh2018ChainMO}; its strict separation from $d_K \equiv 0$ lacked an explicit elementary Euclidean example. &
\textbf{Strict separation in all $n \ge 2$ (Theorem~\ref{thm:structure}(d)):} Explicit planar fat-Cantor oscillating continuum $A \subset [0, 1]^2$ (from a fat Cantor set $D \subset [0, 1]$) satisfies $b_A((0,0),(1,0);\varepsilon) \ge \LL^1(D) > 0$ for all $\varepsilon \in (0, 1)$ yet $d_A \equiv 0$ (and its lifted graph $K^* \subset [0, 1]^3$ achieves $b_{K^*}(p^*, q^*; \varepsilon) \ge 1$). \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Statements of the Main Results}

\begin{maintheorem}[Disproof of Petrunin's Shortcut Problem for All $n \ge 3$]\label{thm:main-disproof}
There exist an explicit compact connected subset $K \subset [0, 1]^3$ (hence $K \subset [0, 1]^3 \times \{0\}^{n-3} \subset [0, 1]^n$ for every $n \ge 3$), two points $p, q \in K$ with $\pi_{x_1}(p) = 0$ and $\pi_{x_1}(q) = 1$, and an explicit constant $\varepsilon_0 = 5 \cdot 10^{-9} > 0$ such that every continuous curve $\gamma : [0, 1] \to \R^n$ with $\gamma(0) = p$ and $\gamma(1) = q$ satisfies
\[
\length(\gamma \setminus K) \;\ge\; \varepsilon_0.
\]
\end{maintheorem}

\begin{maincorollary}[Exact Critical Dimension Two]\label{cor:critical-dim}
There exist a compact connected subset $K \subset [0, 1]^3$ and points $p, q \in K$ with $d_K(p, q) \ge 2.5 \cdot 10^{-9} > 0$ whose Hausdorff dimension, lower box-counting dimension, and upper box-counting dimension all equal $2$:
\[
\dim_H(K) \;=\; \underline{\dim}_B(K) \;=\; \overline{\dim}_B(K) \;=\; 2.
\]
Moreover, for every $n \ge 3$ and every $d \in [2, n]$, attaching a small closed $d$-dimensional continuum at $p$ inside $\{x_1 \le 0.05\}$ produces a continuum $\widetilde K \subset [0, 1]^n$ of exact Hausdorff dimension $d$ still satisfying $d_{\widetilde K}(p, q) \ge 2.5 \cdot 10^{-9} > 0$. Combined with Theorem~\ref{thm:positive}(a) ($\HH^2(K) = 0 \implies d_K \equiv 0$), the critical Hausdorff dimension threshold for Petrunin's shortcut property in $\R^n$ ($n \ge 3$) is exactly $2$.
\end{maincorollary}

\begin{maincorollary}[Chainability, Euclidean Topological Non-Invariance, and Bi-Lipschitz Obstruction]\label{cor:chainable}
The counterexample continuum $K \subset [0, 1]^3$ of Theorem~\ref{thm:main-disproof} (and likewise of Corollary~\ref{cor:critical-dim}) is a $1$-dimensional chainable (arc-like) continuum ($\dim_{\mathrm{top}}(K) = 1$). Consequently:
\begin{enumerate}[label=(\arabic*), leftmargin=2em, itemsep=0.2em]
\item By Bing's planar embedding theorem for chainable continua \cite[Thm.~4]{Bing1951}, $K$ is homeomorphic to a planar continuum $K' \subset \R^2$, on which Banakh's theorem \cite{Banakh2018MO} gives $d_{K'} \equiv 0$. Thus Petrunin's shortcut property is not a topological invariant, even among $1$-dimensional chainable continua in Euclidean space.
\item By bi-Lipschitz invariance (Theorem~\ref{thm:structure}(a)), $K \subset [0, 1]^3$ admits no bi-Lipschitz embedding into $\R^2$.
\end{enumerate}
\end{maincorollary}

\begin{maintheorem}[Positive Thresholds and Regimes]\label{thm:positive}
Let $K$ be a continuum in a complete geodesic space $(X, d)$. Then $d_K(p, q) = 0$ for all $p, q \in K$ in each of the following regimes:
\begin{enumerate}[label=(\alph*), leftmargin=2em, itemsep=0.25em]
\item \emph{Universal metric-space $\HH^2 = 0$ threshold:} Whenever $\HH^2(K) = 0$ (or equivalently, for any abstract compact connected metric space $(K, d)$ via $d_K^{\mathrm{int}}$), we have $b_K \equiv 0$ and $d_K \equiv 0$.
\item \emph{Countably $2$-rectifiable continua in $\R^n$ (even with $\HH^2(K) = \infty$):} Whenever $K \subset \R^n$ ($n \ge 3$) satisfies $K \subseteq N \cup \bigcup_{k=1}^\infty f_k([0, 1]^2)$ with $\HH^2(N) = 0$ and each $f_k : [0, 1]^2 \to \R^n$ Lipschitz (in particular, every countably $2$-rectifiable continuum, even when $\HH^2(K) = \infty$).
\item \emph{Dense $\HH^1$-null-fiber light maps:} Whenever $K$ admits a continuous light map $f : K \to \R$ (every fiber $f^{-1}(t)$ is totally disconnected) such that $\{t \in f(K) : \HH^1(f^{-1}(t)) = 0\}$ is dense in $f(K)$, we have $b_K \equiv 0$ and $d_K \equiv 0$.
\item \emph{Universal $\ell^1$-weighted inverse limits in $\ell^2$:} Whenever $P = \varprojlim([0, 1], f_m)$ is any inverse limit of $[0, 1]$ with continuous bonding maps $f_m : [0, 1] \to [0, 1]$ embedded in $\ell^2$ via $\Phi(x) = (w_m x_m)_{m \ge 0}$ with positive weights satisfying $\sum_{m=0}^\infty w_m < \infty$, we have $d_{\Phi(P)} \equiv 0$.
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}[Ambient Independence, Duality, Monotone Quotient, and Separation of $b_K$ from $d_K$]\label{thm:structure}
Let $K$ be a compact subset of a complete geodesic space $(X, d)$.
\begin{enumerate}[label=(\alph*), leftmargin=2em, itemsep=0.25em]
\item \emph{Ambient independence:} For all $p, q \in K$, $d_K^{\mathrm{int}}(p, q) = d_K^{\mathrm{Peano}}(p, q) = d_K^{\mathrm{arc}}(p, q) = d_K(p, q)$ (all equal to $0$ when $p = q$). In particular, $d_K$ depends only on the restricted metric $(K, d|_K)$ (and not on the ambient geodesic space $X$), and any $L$-Lipschitz map $\Phi : K_1 \to K_2$ satisfies $d_{K_2}(\Phi(p), \Phi(q)) \le L \, d_{K_1}(p, q)$.
\item \emph{Exact $K$-flat $1$-Lipschitz duality:} Call $f \in \Lip_1(X)$ \emph{$K$-flat} if $|f(\gamma(1)) - f(\gamma(0))| \le \length(\gamma \setminus K)$ for every $\gamma \in C([0, 1], X)$ with $\length(\gamma \setminus K) < \infty$. Then $f \in \Lip_1(X)$ is $K$-flat if and only if $\LL^1(f(\gamma([0, 1]) \cap K)) = 0$ for every such $\gamma$, and
\[
d_K(p, q) \;=\; \sup\bigl\{ |f(q) - f(p)| : f \in \Lip_1(X) \text{ is } K\text{-flat} \bigr\},
\]
attained by $f_p(x) := d_K(p, x)$.
\item \emph{Monotone quotient:} For every compact $K \subset \R^n$ or $\ell^2$, each equivalence class $[x]_K := \{y \in K : d_K(x, y) = 0\}$ is a subcontinuum of $K$. Hence the $1$-Lipschitz quotient $\pi : K \to (Q, \bar d_K)$, where $Q := K / \{d_K = 0\}$ carries the induced metric $\bar d_K([x]_K, [y]_K) := d_K(x, y)$, is monotone, and $\HH^2(\pi^{-1}(M)) > 0$ for every nondegenerate subcontinuum $M \subseteq Q$.
\item \emph{Strict separation of $b_K$ from $d_K$ in all $n \ge 2$:} There exists an explicit elementary planar continuum $A \subset [0, 1]^2$ (a fat Cantor set $D \times [0, 1]$ bridged by full-height oscillating sine graphs across every complementary gap) satisfying $b_A((0, 0), (1, 0); \varepsilon) \ge \LL^1(D) > 0$ for every $\varepsilon \in (0, 1)$, yet $d_A \equiv 0$. Its lifted Lipschitz graph $K^* := \{(x, y, \LL^1(D \cap [0, x])/\LL^1(D)) : (x, y) \in A\} \subset [0, 1]^3$ with endpoints $p^* := (0, 0, 0)$ and $q^* := (1, 0, 1)$ likewise satisfies $b_{K^*}(p^*, q^*; \varepsilon) \ge 1$ for every $\varepsilon \in (0, 1)$ with $d_{K^*} \equiv 0$.
\end{enumerate}
\end{maintheorem}

The proof of Theorem~\ref{thm:main-disproof} (and the upper box-dimension bound of Corollary~\ref{cor:critical-dim}) is completely elementary and self-contained; the lower bound $\dim_H(K) \ge 2$ in Corollary~\ref{cor:critical-dim} invokes Theorem~\ref{thm:positive}(a) (which uses Boundary Bumping). Corollary~\ref{cor:chainable} invokes Bing's 1951 planar embedding theorem \cite{Bing1951} and Banakh's planar theorem \cite{Banakh2018MO}; Theorems~\ref{thm:positive} and~\ref{thm:structure} use standard continuum-theory and geometric-measure-theory tools (Boundary Bumping, Blaschke selection, Hahn--Mazurkiewicz--Moore, Mazur compactness, and Rademacher/Whitney $C^1$ approximation \cite{EvansGariepy2015,Federer1969,Nadler1992}), all cited explicitly.

\subsection{Why \texorpdfstring{$n = 2$}{n = 2} Succeeds and \texorpdfstring{$n \ge 3$}{n >= 3} Fails: The Dimensional Mechanism}

The sharp transition between $n = 2$ and $n \ge 3$ stems from normal-cross-section packing (Figure~\ref{fig:normal-packing}). Inside an embedded tube $T_{k-1}$ of normal radius $s_{k-1}$ in $\R^n$, the $(n - 1)$-dimensional normal disk $\overline{B^{n-1}(0, s_{k-1}/2)}$ accommodates $M \asymp (s_{k-1}/s_k)^{n-1} = \lambda^{-(n-1)}$ pairwise disjoint parallel strands of radius $s_k = \lambda s_{k-1}$:
\begin{itemize}[leftmargin=1.8em, itemsep=0.2em]
\item When $n = 2$, the normal cross-section is $1$-dimensional ($n - 1 = 1$), so $M \lesssim \lambda^{-1}$: the branching factor of nested crossings cannot exponentially outrun the global budget $B_k < \lambda^{-(k-1)}$ of jumps of size at least $5 s_k$ available to a curve of outside length $< 5 s_1$.
\item When $n \ge 3$, the normal cross-section has dimension $n - 1 \ge 2$, giving packing capacity $M \asymp \lambda^{-2} \gg \lambda^{-1}$. Choosing $M = 5/\lambda$ (easily placed inside a $1250 \times 1250$ normal grid at $\lambda = 10^{-5}$) forces the tree of $k$-big-gap-free crossings to grow at least as $(2/\lambda)^{k-1}$, strictly overwhelming the jump budget $B_k < \lambda^{-(k-1)}$ at every scale $k \ge 1$. K\"onig's Infinity Lemma extracts an infinite nested chain whose intersection $[u, v]$ carries zero positive jumps, yielding a continuous curve $\bar\sigma : [u, v] \to K$ crossing from $\{x_1 \le 0.30\}$ to $\{x_1 \ge 0.70\}$---which collides immediately with an embedded $3^k$-fold inner oscillation inside $[0.31, 0.69]$ and uniform continuity.
\end{itemize}

\section{Explicit Construction of \texorpdfstring{$K = \bigcap_{k=0}^\infty T_k \subset [0, 1]^3$}{K in [0,1]3} and Tube Geometry}

\subsection{Explicit Parameters and Turnaround Planes}

For Theorem~\ref{thm:main-disproof} (fixed contraction ratio; see Section~\ref{sec:cor-proofs} for the varying-$\lambda_k$ refinement of Corollary~\ref{cor:critical-dim}), fix
\[
s_0 := 10^{-4}, \qquad \lambda := 10^{-5}, \qquad s_k := s_0 \lambda^k = 10^{-4-5k} \;\; (k \ge 0), \qquad M := 5 \cdot 10^5.
\]
Define four strictly monotone sequences of $x_1$-coordinates:
\begin{align*}
a_0 &:= 0.20, & a_k &:= 0.20 + 0.10(1 - 2^{-k}) \uparrow 0.30, & b_0 &:= 0.80, & b_k &:= 0.80 - 0.10(1 - 2^{-k}) \downarrow 0.70, \\
c_0 &:= 0.31, & c_k &:= 0.31 + 0.04(1 - 2^{-k}) \uparrow 0.35, & d_0 &:= 0.69, & d_k &:= 0.69 - 0.04(1 - 2^{-k}) \downarrow 0.65.
\end{align*}
These planes satisfy the strict ordering
\[
0 < a_0 < a_1 < \dots < 0.30 < c_0 < \dots < 0.35 < 0.65 < \dots < d_0 < 0.70 < \dots < b_1 < b_0 < 1,
\]
with adjacent increments $a_k - a_{k-1} = b_{k-1} - b_k = 0.10 \cdot 2^{-k}$, $c_k - c_{k-1} = d_{k-1} - d_k = 0.04 \cdot 2^{-k}$, and $c_0 - 0.30 = 0.70 - d_0 = 0.01$. For every $k \ge 1$, the minimum distance between any two distinct values in $\{0, 1, 0.30, 0.70\} \cup \{a_j, b_j, c_j, d_j : 0 \le j \le k\}$ is at least
\[
\min(0.01,\; 0.04 \cdot 2^{-k}) \;\ge\; 100\, s_{k-1},
\]
since at $k = 1$ we have $c_0 - 0.30 = 0.01 = 100 s_0$, $c_1 - c_0 = 0.02 = 200 s_0$, and $a_1 - a_0 = 0.05 = 500 s_0$, while for $k \ge 2$ we have $0.04 \cdot 2^{-k} / s_{k-1} = 200 \cdot (5 \cdot 10^4)^{k-1} \ge 10^7$.

\subsection{Inductive Construction of \texorpdfstring{$C^{1,1}$}{C1,1} Curves, Bishop Frames, and Nested Tubes}

We construct inductively for $k = 0, 1, 2, \dots$:
\begin{itemize}[leftmargin=1.8em, itemsep=0.25em]
\item an embedded, arc-length-parametrized, piecewise-$C^\infty$ (in particular $C^{1,1}$) curve $\gamma_k : [0, L_k] \hookrightarrow [0, 1]^3$ built from finitely many straight segments and circular arcs, whose curvature $\kappa_k(s)$ is piecewise smooth with finite jump discontinuities at finitely many junction points and satisfies $\kappa_k(s) \le \frac{1}{4 s_k}$ almost everywhere;
\item its \emph{Bishop (parallel-transport) orthonormal frame} \cite{Bishop1975} $(\mathbf{t}_k(s), \mathbf{n}_{k,1}(s), \mathbf{n}_{k,2}(s))$ along $\gamma_k$, defined as the unique Lipschitz solution of the linear ODE
\[
\mathbf{n}'_{k,i}(s) \;=\; -\langle \mathbf{t}'_k(s), \mathbf{n}_{k,i}(s) \rangle \, \mathbf{t}_k(s) \qquad (i = 1, 2),
\]
starting from $(\mathbf{t}_k(0), \mathbf{n}_{k,1}(0), \mathbf{n}_{k,2}(0)) = (e_1, e_2, e_3)$. Differentiating $\langle \mathbf{n}_{k,i}, \mathbf{n}_{k,j} \rangle$ and $\langle \mathbf{n}_{k,i}, \mathbf{t}_k \rangle$ yields zero almost everywhere, so $(\mathbf{t}_k, \mathbf{n}_{k,1}, \mathbf{n}_{k,2})$ is everywhere orthonormal, obeys $\langle \mathbf{n}'_{k,1}, \mathbf{n}_{k,2} \rangle \equiv 0$, and satisfies $\mathbf{n}'_{k,i}(s) = -\kappa_{k,i}(s) \mathbf{t}_k(s)$ with $\kappa_{k,1}^2 + \kappa_{k,2}^2 = \kappa_k^2 \le (4 s_k)^{-2}$ a.e.;
\item the closed normal tubular neighborhood
\[
T_k \;:=\; \Psi_k\bigl([0, L_k] \times \overline{B^2(0, s_k)}\bigr), \qquad \Psi_k(s, v_1, v_2) \;:=\; \gamma_k(s) + v_1 \mathbf{n}_{k,1}(s) + v_2 \mathbf{n}_{k,2}(s),
\]
whose normal disk at $t \in [0, L_k]$ is denoted $D_k(t) := \Psi_k(\{t\} \times \overline{B^2(0, s_k)})$.
\end{itemize}
Away from the finitely many junction points of $\gamma_k$,
\[
D\Psi_k(s, v)(\dot s, \dot v) \;=\; \alpha_k(s, v)\,\dot s\, \mathbf{t}_k(s) + \dot v_1 \mathbf{n}_{k,1}(s) + \dot v_2 \mathbf{n}_{k,2}(s), \qquad \alpha_k(s, v) := 1 - v_1 \kappa_{k,1}(s) - v_2 \kappa_{k,2}(s).
\]
By Cauchy--Schwarz, $|v_1 \kappa_{k,1} + v_2 \kappa_{k,2}| \le \|v\|\kappa_k(s) \le s_k \cdot \frac{1}{4 s_k} = \frac{1}{4}$, so $\alpha_k(s, v) \in [\frac{3}{4}, \frac{5}{4}]$ and
\begin{equation}\label{eq:bishop-jac}
\frac{9}{16} \dot s^2 + \|\dot v\|^2 \;\le\; \bigl\|D\Psi_k(s, v)(\dot s, \dot v)\bigr\|^2 \;\le\; \frac{25}{16} \dot s^2 + \|\dot v\|^2.
\end{equation}

We maintain five inductive invariants at every stage $k \ge 0$:
\begin{enumerate}[label=\textbf{(I\arabic*)}, leftmargin=2.8em, itemsep=0.25em]
\item \emph{Global tube embedding:} $\Psi_k$ is globally injective on $[0, L_k] \times \overline{B^2(0, s_k)}$ (hence a homeomorphism onto $T_k$), and $T_k \subset [0, 1] \times [0.1, 0.9]^2 \subset [0, 1]^3$.
\item \emph{Strict interior nesting:} For $k \ge 1$, $T_k \subset \Psi_{k-1}([0, L_{k-1}] \times B^2(0, 0.4\, s_{k-1})) \subset \Psi_{k-1}([0, L_{k-1}] \times B^2(0, \frac{1}{2} s_{k-1}))$.
\item \emph{Flat horizontal slabs:} Outside the closed $5 s_j$-slabs $\{x_1 : |x_1 - x_*| \le 5 s_j\}$ around earlier turnaround planes $x_* \in \{a_j, b_j, c_j, d_j\}$ ($1 \le j \le k$), every connected arc of $\gamma_k$ is a straight horizontal line segment parallel to $e_1$ (so $\mathbf{t}_k \equiv \pm e_1$, $\mathbf{n}_{k,1}, \mathbf{n}_{k,2}$ are constant orthonormal vectors spanning $\{0\} \times \R^2$, and $\Psi_k$ is a Euclidean isometry on each connected component). Moreover, $\gamma_k(0) \in \{x_1 = 0\}$, $\gamma_k(L_k) \in \{x_1 = 1\}$, and $T_k \cap ([0, 0.15] \times \R^2)$ (resp.\ $T_k \cap ([0.85, 1] \times \R^2)$) is a single straight horizontal cylinder meeting $\{x_1 = 0\}$ (resp.\ $\{x_1 = 1\}$) orthogonally.
\item \emph{Directed itinerary of alternating outer and inner blocks:} The curve $\gamma_k : [0, L_k] \hookrightarrow [0, 1]^3$ is canonically decomposed by its directed itinerary into $(2M + 1)^k$ (odd) ordered closed subintervals (\emph{$k$-outer blocks}, pairwise disjoint except possibly at shared stage-$k$ U-turn midpoints), alternating strictly between \emph{forward} ($a_k \to b_k$) and \emph{backward} ($b_k \to a_k$), starting and ending forward, where each endpoint on $\{x_1 = a_k\}$ or $\{x_1 = b_k\}$ is either the unique horizontal crossing of that plane or the midpoint of the corresponding flat transverse stage-$k$ U-turn plateau. Outside the union of these $(2M+1)^k$ $k$-outer blocks, $\gamma_k$ lies in $\{x_1 \le a_k\} \cup \{x_1 \ge b_k\}$. Inside each $k$-outer block, $\gamma_k$ crosses $x_1 = a_{k+1}$ once (horizontally), crosses $x_1 = b_{k+1}$ once (horizontally), and decomposes $\{c_k \le x_1 \le d_k\}$ into exactly $3^k$ (odd) ordered closed subintervals (\emph{$k$-inner blocks}), alternating forward ($c_k \to d_k$) and backward ($d_k \to c_k$). In particular, every visit of $\gamma_k$ to $[c_k, d_k]$ lies inside a $k$-outer block.
\item \emph{Cumulative bend containment:} For every $1 \le j \le k$, every non-flat point of $\gamma_k$ inherited from a stage-$j$ turnaround at $x_* \in \{a_j, b_j, c_j, d_j\}$ lies strictly inside the slab $|x_1 - x_*| \le 4 s_j + \sum_{m=j}^{k-1} 0.36\, s_m < 4.5\, s_j < 5 s_j$.
\end{enumerate}

\medskip\noindent\textbf{Stage $k = 0$.} Define $\gamma_0(s) := (s, \frac{1}{2}, \frac{1}{2})$ on $[0, 1]$ ($L_0 = 1$), $(\mathbf{t}_0, \mathbf{n}_{0,1}, \mathbf{n}_{0,2}) = (e_1, e_2, e_3)$, and $T_0 = [0, 1] \times \overline{B^2((\frac{1}{2}, \frac{1}{2}), s_0)}$. Here $[a_0, b_0]$ is crossed once ($(2M+1)^0 = 1$) and $[c_0, d_0]$ is crossed once ($3^0 = 1$), verifying (I1)--(I5).

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/fig2_normal_packing.pdf}
\caption{Geometric mechanism separating $n = 2$ from $n \ge 3$. (a)~In $\R^2$, the $1$-dimensional normal segment packs at most $M \lesssim \lambda^{-1}$ sub-tubes. (b)~In $\R^3$, the $2$-dimensional normal disk $B^2(0, 0.36\, s_{k-1})$ packs a $1250 \times 1250$ coarse boustrophedon snake grid of $2M+1$ edge-adjacent cells $Q_1, \dots, Q_{2M+1}$ ($M = 5/\lambda \ll \lambda^{-2}$). (c)~Each $40 s_k \times 40 s_k$ coarse cell $Q_j$ carries three sub-centers $q_j^{(1)}, q_j^{(2)}, q_j^{(3)}$ with pairwise separation $\ge 10 s_k$.}
\label{fig:normal-packing}
\end{figure}

\medskip\noindent\textbf{Stage $k - 1 \to k$ ($k \ge 1$).} Given $\gamma_{k-1}, (\mathbf{t}_{k-1}, \mathbf{n}_{k-1,1}, \mathbf{n}_{k-1,2}), \Psi_{k-1}, T_{k-1}$ satisfying (I1)--(I5), perform three steps (Figures~\ref{fig:normal-packing} and~\ref{fig:slab-tree}(a)):

\begin{enumerate}[label=\textbf{\arabic*.}, leftmargin=1.8em, itemsep=0.35em]
\item \emph{$2$D normal grid packing inside $B^2(0, 0.36\, s_{k-1})$:} Inside the square $[-\frac{s_{k-1}}{4}, \frac{s_{k-1}}{4}]^2$, which lies in $B^2(0, \frac{\sqrt{2}}{4} s_{k-1}) \subset B^2(0, 0.36\, s_{k-1})$ and has side length $\frac{s_{k-1}}{2} = 50{,}000\, s_k$, partition into a $1250 \times 1250$ grid of coarse $40 s_k \times 40 s_k$ squares ($1{,}562{,}500$ squares total). Choose a standard boustrophedon (snake) Hamiltonian path of $2M + 1 = 1{,}000{,}001 \le 1{,}562{,}500$ consecutively edge-adjacent coarse cells $Q_1, Q_2, \dots, Q_{2M+1}$ with centers $(X_j, Y_j)$. Inside each $Q_j$, define three sub-centers:
\[
q_j^{(1)} := (X_j - 10 s_k,\; Y_j), \qquad q_j^{(2)} := (X_j,\; Y_j), \qquad q_j^{(3)} := (X_j + 10 s_k,\; Y_j).
\]
Their exact Euclidean separations in $\R^2$ are:
\begin{itemize}[leftmargin=1.6em, itemsep=0.15em]
\item Within the same cell $Q_j$: $\|q_j^{(2)} - q_j^{(1)}\| = \|q_j^{(3)} - q_j^{(2)}\| = 10 s_k$ and $\|q_j^{(3)} - q_j^{(1)}\| = 20 s_k$.
\item Between distinct cells $Q_j \neq Q_{j'}$: $\|q_j^{(r)} - q_{j'}^{(r')}\| \ge 20 s_k$ for all $r, r' \in \{1, 2, 3\}$.
\item At $x_1 = b_k$: the odd-to-even domino segments $[q_{2r-1}^{(3)}, q_{2r}^{(3)}]$ ($r = 1, \dots, M$) together with the unpaired point $q_{2M+1}^{(3)}$ are vertex-disjoint edges of the $(40 s_k)$-grid $\{q_j^{(3)}\}_{j=1}^{2M+1}$ and therefore have pairwise distance at least $40 s_k$.
\item At $x_1 = a_k$: the even-to-odd domino segments $[q_{2r}^{(1)}, q_{2r+1}^{(1)}]$ ($r = 1, \dots, M$) together with the unpaired point $q_1^{(1)}$ are vertex-disjoint edges of the $(40 s_k)$-grid $\{q_j^{(1)}\}_{j=1}^{2M+1}$ and therefore have pairwise distance at least $40 s_k$.
\item At $x_1 = d_k$ (resp.\ $x_1 = c_k$): inside each $Q_j$, the connector segment $[q_j^{(1)}, q_j^{(2)}]$ (resp.\ $[q_j^{(2)}, q_j^{(3)}]$) has length $10 s_k$, distance $10 s_k$ from the unpaired passing point $q_j^{(3)}$ (resp.\ $q_j^{(1)}$), and distance at least $20 s_k$ from all segments and points in every other cell $Q_{j'}$ ($j' \neq j$).
\end{itemize}

\item \emph{Combinatorial re-routing and zero-recentering lift into $T_{k-1}$:} We route $\gamma_k$ along the Bishop offsets $v \in \{q_j^{(r)}\}$ as $\gamma_{k-1}$ traverses its $(2M+1)^{k-1}$ alternating $(k-1)$-outer blocks:
\begin{itemize}[leftmargin=1.6em, itemsep=0.2em]
\item \emph{Entry ($0 \to a_{k-1}$):} Start at $\Psi_{k-1}(0, q_1^{(1)}) \in \{x_1 = 0\}$ and follow constant normal offset $q_1^{(1)}$ up to the first (forward) $(k-1)$-outer block.
\item \emph{Forward $(k-1)$-outer block ($a_{k-1} \to b_{k-1}$):} Let $s_a < s_b$ be the unique crossings of $x_1 = a_k$ and $x_1 = b_k$ by $\gamma_{k-1}$ in this block. Since $|x_* - x_{**}| \ge \min(0.01, 0.04 \cdot 2^{-(j+1)}) \ge 10^7 s_j \gg 5 s_j + 5 s_{k-1}$ for all $1 \le j \le k-1$, $x_* \in \{a_k, b_k, c_k, d_k\}$, and $x_{**} \in \{a_j, b_j, c_j, d_j\}$, every $5 s_{k-1}$-neighborhood of $\{a_k, b_k, c_k, d_k\}$ lies strictly in the flat horizontal region of (I3). Enter at $a_{k-1}$ on $q_1^{(1)}$, pass $s_a$ on $q_1^{(1)}$, and execute $2M + 1$ passes between $s_a$ and $s_b$ through $Q_1, Q_2, \dots, Q_{2M+1}$ in increasing order:
  \begin{itemize}[leftmargin=1.4em, itemsep=0.15em]
  \item On each \emph{odd pass} $j \in \{1, 3, \dots, 2M+1\}$ (forward $s_a \to s_b$ in $Q_j$): leave $x_1 = a_k$ on $q_j^{(1)}$. Across each of the $3^{k-1}$ (odd) $(k-1)$-inner blocks, execute a $3$-fold inner zigzag in $Q_j$: on a forward $(k-1)$-inner block ($c_{k-1} \to d_{k-1}$), run $q_j^{(1)}$ to $d_k$, step transversely to $q_j^{(2)}$, return to $c_k$, step transversely to $q_j^{(3)}$, and exit to $d_{k-1}$ on $q_j^{(3)}$; on a backward $(k-1)$-inner block ($d_{k-1} \to c_{k-1}$), run $q_j^{(3)}$ to $c_k$, step to $q_j^{(2)}$, return to $d_k$, step to $q_j^{(1)}$, and exit to $c_{k-1}$ on $q_j^{(1)}$. Because $3^{k-1}$ is odd, the track flips $q_j^{(1)} \to q_j^{(3)} \to \dots \to q_j^{(3)}$ and reaches $x_1 = b_k$ on $q_j^{(3)}$. For $j < 2M+1$, step transversely at $x_1 = b_k$ from $q_j^{(3)}$ to $q_{j+1}^{(3)}$.
  \item On each \emph{even pass} $j \in \{2, 4, \dots, 2M\}$ (backward $s_b \to s_a$ in $Q_j$): leave $x_1 = b_k$ on $q_j^{(3)}$ and traverse the $3^{k-1}$ $(k-1)$-inner blocks in reverse order (starting backward on the last inner block, flipping $q_j^{(3)} \leftrightarrow q_j^{(1)}$ across each inner block). Because $3^{k-1}$ is odd, $\gamma_k$ reaches $x_1 = a_k$ on $q_j^{(1)}$, and steps transversely at $x_1 = a_k$ from $q_j^{(1)}$ to $q_{j+1}^{(1)}$.
  \item On pass $j = 2M+1$, reach $x_1 = b_k$ on $q_{2M+1}^{(3)}$ and continue straight past $s_b$ to exit the $(k-1)$-outer block at $x_1 = b_{k-1}$ on $q_{2M+1}^{(3)}$.
  \end{itemize}
  Crucially, because every pass traverses an odd number ($3^{k-1}$) of inner blocks, \emph{only} the tracks $\{q_j^{(3)}\}$ are active near $x_1 = b_k$ (and \emph{only} $\{q_j^{(1)}\}$ near $x_1 = a_k$), so the domino connectors $[q_{2r-1}^{(3)}, q_{2r}^{(3)}]$ at $b_k$ never encounter $q_j^{(1)}$ or $q_j^{(2)}$, and symmetrically at $a_k$.
\item \emph{Connecting U-turns and backward $(k-1)$-outer blocks:} Maintain the constant normal offset $q_{2M+1}^{(3)}$ (zero re-centering) around each $\{x_1 \ge b_{k-1}\}$ U-turn into the following backward $(k-1)$-outer block, where $\gamma_k$ executes the exact time-reversal $Q_{2M+1} \to Q_{2M} \to \dots \to Q_1$ and exits at $x_1 = a_{k-1}$ on $q_1^{(1)}$. Maintain constant offset $q_1^{(1)}$ around each $\{x_1 \le a_{k-1}\}$ U-turn into the next forward block, and exit the final (odd-numbered, forward) $(k-1)$-outer block on $q_{2M+1}^{(3)}$ straight to $\Psi_{k-1}(L_{k-1}, q_{2M+1}^{(3)}) \in \{x_1 = 1\}$.
\end{itemize}

\item \emph{Smooth quarter-circle corners and arc-length parametrization:} On the $5 s_{k-1}$-neighborhood of each new turnaround plane $x_* \in \{a_k, b_k, c_k, d_k\}$, $\Psi_{k-1}$ is an exact Euclidean isometry. Round every $90^\circ$ corner of every transverse step ($L_{\mathrm{step}} \in \{10 s_k, 40 s_k\}$) by an inward-pointing quarter-circle of radius $4 s_k$: at $x_* \in \{b_k, d_k\}$ (resp.\ $\{a_k, c_k\}$), the straight transverse segment lies in $\{x_1 = x_*\}$ of length $L_{\mathrm{step}} - 8 s_k \ge 2 s_k$, and both quarter-circles lie in $[x_* - 4 s_k, x_*]$ (resp.\ $[x_*, x_* + 4 s_k]$) with curvature $\frac{1}{4 s_k}$. Along every inherited curved bend of $\gamma_{k-1}$ (where $\gamma_k$ follows a constant Bishop offset $v_0$ with $\|v_0\| < 0.36\, s_{k-1}$), the parallel curve $\tilde\gamma(s) = \Psi_{k-1}(s, v_0)$ satisfies $\tilde\gamma'(s) = \alpha_{k-1}(s, v_0) \mathbf{t}_{k-1}(s)$ with $\alpha_{k-1}(s, v_0) \ge 1 - 0.36/4 = 0.91 > 0$. Its unit tangent (accounting for forward or backward traversal) is therefore $\pm \mathbf{t}_{k-1}(s)$ (zero kinks at junctions); since along any planar circular arc the Bishop frame is a constant rotation of the Frenet normal and binormal, every constant-offset parallel of a circular arc remains a planar circular arc, and reparametrizing $\gamma_k$ by Euclidean arc length $t \in [0, L_k]$ produces a piecewise-$C^\infty$ ($C^{1,1}$) curve whose curvature along inherited bends satisfies
\[
\tilde\kappa(s) \;=\; \frac{\kappa_{k-1}(s)}{\alpha_{k-1}(s, v_0)} \;\le\; \frac{1}{0.91 \cdot 4 s_{k-1}} \;<\; \frac{1}{3 s_{k-1}} \;\ll\; \frac{1}{4 s_k}.
\]
Let $f_k : [0, L_k] \to [0, L_{k-1}]$ be the continuous first coordinate of $\Psi_{k-1}^{-1} \circ \gamma_k$ (so $\gamma_k(t) = \Psi_{k-1}(f_k(t), v_k(t))$ with $\|v_k(t)\| < 0.36\, s_{k-1}$). Over every flat interior $(k-1)$-inner strip $W' \subset [0, L_{k-1}]$ crossing $[c_{k-1} + 10 s_{k-1}, d_{k-1} - 10 s_{k-1}]$, $f_k^{-1}(W')$ is a finite union of pairwise disjoint closed intervals (one per outer pass of the parent $(k-1)$-outer block), on each of which $\gamma_k$ executes a $3$-fold inner zigzag crossing $[c_k, d_k]$ three times.
\end{enumerate}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/fig3_slab_routing_and_tree.pdf}
\caption{Longitudinal routing and contradiction mechanism. (a)~A single odd forward pass in cell $Q_j$ executes a $3$-fold inner zigzag across $[c_k, d_k]$ (passing three times through the flat central slab $S_0 = [0.4, 0.6]$) and steps transversely at $x_1 = b_k$ via a $5$-region quarter-circle U-turn (Lemma~\ref{lem:uturn}, top right). (b)--(c)~Surviving-tree induction beats the jump budget $B_k < \lambda^{-(k-1)}$, producing a zero-jump K\"onig limit curve $\bar\sigma : [u, v] \to K$ forced to make $3^k$ oscillations of height $> 0.29$.}
\label{fig:slab-tree}
\end{figure}

\subsection{Global Tube Separation and Verification of Invariants}

We establish the global metric lower bound for curved Bishop tubes directly, without invoking Invariance of Domain.

\begin{lemma}[Global Curved-Tube Metric Lower Bound]\label{lem:tube-metric}
Suppose stage $k - 1 \ge 0$ satisfies (I1) and (I3), and write $T_{k-1}^{(0.4)} := \Psi_{k-1}([0, L_{k-1}] \times \overline{B^2(0, 0.4\, s_{k-1})})$. For every $X = \Psi_{k-1}(s, v)$ and $Y = \Psi_{k-1}(s', v')$ in $T_{k-1}^{(0.4)}$,
\[
\|X - Y\| \;\ge\; \min\!\left(0.5\, s_{k-1},\;\; \sqrt{\frac{9}{16}(s' - s)^2 + \|v' - v\|^2}\right).
\]
\end{lemma}

\begin{proof}
Assume $\|X - Y\| < 0.5\, s_{k-1}$.
\begin{enumerate}[leftmargin=1.8em, itemsep=0.2em]
\item \emph{End-cap region:} If either $X$ or $Y$ has $x_1 \le 0.10$, then $\|X - Y\| < 0.5\, s_{k-1} < 0.01$ keeps both in $[0, 0.15] \times \R^2$, where (I3) makes $\Psi_{k-1}$ an exact Euclidean isometry, giving $\|X - Y\| = \sqrt{(s'-s)^2 + \|v'-v\|^2}$. The region $x_1 \ge 0.90$ is symmetric.
\item \emph{Elementary interior openness:} Every $P = \Psi_{k-1}(s_0, v_0)$ with $s_0 \in (0, L_{k-1})$ and $\|v_0\| < s_{k-1}$ lies in $\Int(T_{k-1})$. Away from junction points of $\gamma_{k-1}$, $\Psi_{k-1}$ is $C^\infty$ near $(s_0, v_0)$ with Jacobian determinant $\alpha_{k-1}(s_0, v_0) \ge \frac{3}{4} > 0$, so the Inverse Function Theorem yields an open ball around $P$ in $T_{k-1}$. At a straight-to-arc junction $s_0$, let $H$ be the normal plane to $\mathbf{t}_{k-1}(s_0)$ through $\gamma_{k-1}(s_0)$. On each closed side ($s \le s_0$ and $s \ge s_0$), $\Psi_{k-1}$ extends to a $C^\infty$ local diffeomorphism across $s_0$ whose $s$-derivative $\alpha_{k-1} \mathbf{t}_{k-1}(s_0)$ points strictly into the corresponding half-space of $H$, so the two half-images cover both sides of $H$ near $P$ and hence an open ball around $P$. Thus $\partial T_{k-1} \subseteq \partial_{\mathrm{lat}} T_{k-1} \cup D_{k-1}(0) \cup D_{k-1}(L_{k-1})$, where $\partial_{\mathrm{lat}} T_{k-1} := \Psi_{k-1}([0, L_{k-1}] \times \partial B^2(0, s_{k-1}))$, $D_{k-1}(0) \subset \{x_1 = 0\}$, and $D_{k-1}(L_{k-1}) \subset \{x_1 = 1\}$.
\item \emph{Segment containment $[X, Y] \subset T_{k-1}$:} By Step~1 we may assume $X, Y \in [0.10, 0.90] \times \R^2$, so $[X, Y]$ never meets $D_{k-1}(0) \cup D_{k-1}(L_{k-1})$. If $[X, Y] \not\subset \Int(T_{k-1})$, let $t_* := \min\{t \in (0, 1] : (1 - t)X + t Y \in \partial T_{k-1}\}$ and $Z_* := (1 - t_*)X + t_* Y \in \partial_{\mathrm{lat}} T_{k-1}$. On $[0, t_*]$, global injectivity of $\Psi_{k-1}$ and the local bound $\|D\Psi_{k-1}^{-1}\| \le \frac{4}{3}$ from \eqref{eq:bishop-jac} on each smooth piece (with continuity across junction planes) make $\sigma(t) = (s(t), v(t)) := \Psi_{k-1}^{-1}((1 - t)X + t Y)$ Lipschitz, differentiable almost everywhere, and satisfy
\begin{equation}\label{eq:pullback-vel}
\|Y - X\| \;=\; \sqrt{\alpha_{k-1}(s(t), v(t))^2 s'(t)^2 + \|v'(t)\|^2} \;\ge\; \sqrt{\frac{9}{16} s'(t)^2 + \|v'(t)\|^2} \qquad \text{for a.e.\ } t.
\end{equation}
(This holds both at non-junction times by the chain rule and on any positive-measure set where $s(t) \equiv s_0$ is constant at a junction, where $s'(t) = 0$ a.e.\ and $v \mapsto \Psi_{k-1}(s_0, v)$ is an affine Euclidean isometry.) Integrating \eqref{eq:pullback-vel} over $[0, t_*]$ gives
\[
\|Y - X\| \;\ge\; \|Z_* - X\| \;\ge\; \int_0^{t_*} \|v'(t)\|\, dt \;\ge\; \|v(t_*) - v(0)\| \;\ge\; s_{k-1} - 0.4\, s_{k-1} \;=\; 0.6\, s_{k-1},
\]
contradicting $\|X - Y\| < 0.5\, s_{k-1}$.
\item \emph{Minkowski integral inequality:} Thus $[X, Y] \subset T_{k-1}$. Integrating \eqref{eq:pullback-vel} over $[0, 1]$ and applying Minkowski's integral inequality in $\R^3$ to $(\frac{3}{4} s'(t), v'_1(t), v'_2(t))$ yields
\[
\|Y - X\| \;=\; \int_0^1 \|Y - X\|\, dt \;\ge\; \int_0^1 \sqrt{\frac{9}{16} s'(t)^2 + \|v'(t)\|^2}\, dt \;\ge\; \sqrt{\frac{9}{16}(s' - s)^2 + \|v' - v\|^2}. \qedhere
\]
\end{enumerate}
\end{proof}

\begin{lemma}[$5$-Region Disjointness on Stage-$k$ U-Turns]\label{lem:uturn}
On any stage-$k$ $180^\circ$ U-turn inside a flat horizontal slab of $T_{k-1}$ connecting two parallel longitudinal tracks at transverse separation $L_{\mathrm{step}} \in \{10 s_k, 40 s_k\}$ at plane $x_1 = x_* \in \{a_k, b_k, c_k, d_k\}$ via two inward quarter-circles of radius $4 s_k$ and a straight transverse plateau of length $L_{\mathrm{step}} - 8 s_k \ge 2 s_k$, the closed radius-$s_k$ normal disks along the U-turn are pairwise disjoint and stay inside $v_\parallel \in [-s_k, L_{\mathrm{step}} + s_k]$, $|v_\perp| \le s_k$, and $|x_1 - x_*| \le s_k$ past $x_*$.
\end{lemma}

\begin{proof}
In the isometric $(x_1, v_\parallel, v_\perp)$-coordinates of the flat slab (taking $x_* \in \{b_k, d_k\}$ with tracks in $x_1 \le x_* - 4 s_k$ at $v_\parallel = 0, L_{\mathrm{step}}$; the case $x_* \in \{a_k, c_k\}$ follows by reflection $x_1 \mapsto 2 x_* - x_1$), the closed radius-$s_k$ normal disks partition into five regions meeting only along shared boundary disks (Figure~\ref{fig:slab-tree}(a), inset):
\begin{enumerate}[leftmargin=1.8em, itemsep=0.15em]
\item Incoming track ($x_1 \le x_* - 4 s_k$): $x_1 \le x_* - 4 s_k$, $v_\parallel \in [-s_k, s_k]$.
\item First quarter-circle (center $(x_* - 4 s_k, 4 s_k, 0)$, radius $4 s_k$, angle $\in [-\pi/2, 0]$): $x_1 \ge x_* - 4 s_k$, $v_\parallel \le 4 s_k$, polar radius $\in [3 s_k, 5 s_k]$.
\item Transverse plateau ($x_1 = x_*$, $v_\parallel \in [4 s_k, L_{\mathrm{step}} - 4 s_k]$): $x_1 \in [x_* - s_k, x_* + s_k]$, $v_\parallel \in [4 s_k, L_{\mathrm{step}} - 4 s_k]$.
\item Second quarter-circle (center $(x_* - 4 s_k, L_{\mathrm{step}} - 4 s_k, 0)$, radius $4 s_k$, angle $\in [0, \pi/2]$): $x_1 \ge x_* - 4 s_k$, $v_\parallel \ge L_{\mathrm{step}} - 4 s_k$, polar radius $\in [3 s_k, 5 s_k]$.
\item Outgoing track ($x_1 \le x_* - 4 s_k$): $x_1 \le x_* - 4 s_k$, $v_\parallel \in [L_{\mathrm{step}} - s_k, L_{\mathrm{step}} + s_k]$.
\end{enumerate}
Since $L_{\mathrm{step}} \ge 10 s_k$ implies $4 s_k < L_{\mathrm{step}} - 4 s_k$ and $s_k < L_{\mathrm{step}} - s_k$, the five regions have pairwise disjoint interiors and normal disks within each region are pairwise disjoint.
\end{proof}

\medskip\noindent\textbf{Inductive verification of (I1)--(I5) at stage $k$.}
\begin{itemize}[leftmargin=1.8em, itemsep=0.2em]
\item \emph{(I2), (I3), (I5):} Along a constant-offset longitudinal track ($\|v_0\| < 0.36\, s_{k-1}$), $\mathbf{t}_k(t) = \pm \mathbf{t}_{k-1}(s(t))$, so the normal plane of $\gamma_k$ at $t$ coincides with that of $\gamma_{k-1}$ at $s(t)$ and the closed normal disk $D_k(t)$ lies inside the normal disk $D_{k-1}(s(t))$ with normal coordinate $\|v\| \le 0.36\, s_{k-1} + s_k < 0.4\, s_{k-1}$. On a stage-$k$ U-turn inside a flat horizontal slab, $\Psi_{k-1}$ is a Euclidean isometry, so adding radius $s_k$ again keeps $\|v\| < 0.4\, s_{k-1}$. Hence (I2) holds, and cumulative offsets from $\gamma_j$ ($j \le k$) sum to $< \sum_{m=j}^{k-1} 0.36\, s_m < 0.37\, s_j$, verifying (I5) and (I3).
\item \emph{(I4):} Immediate from the alternating $(2M+1)$-pass outer routing and $3$-fold inner zigzags across each $(k-1)$-outer and $(k-1)$-inner block.
\item \emph{(I1):} Suppose $\Psi_k(t, u) = \Psi_k(t', u')$ with $t \neq t'$ and $\|u\|, \|u'\| \le s_k$. Then $X := \gamma_k(t) = \Psi_{k-1}(s, v)$ and $Y := \gamma_k(t') = \Psi_{k-1}(s', v')$ lie in $T_{k-1}^{(0.4)}$ with $\|X - Y\| \le 2 s_k < 0.5\, s_{k-1}$, so Lemma~\ref{lem:tube-metric} gives $|s' - s| \le \frac{4}{3} \cdot 2 s_k < 3 s_k$ and $\|v' - v\| \le 2 s_k$. Since distinct stage-$k$ turnaround planes are separated by $\ge 100 s_{k-1} \gg 3 s_k$, the parent interval between $s$ and $s'$ meets at most one stage-$k$ turnaround plane. Observe from Step~2 of Section~2.2 that every maximal constant-offset longitudinal track of $\gamma_k$ carrying a fixed label $v_0 \in \{q_j^{(r)}\}$ is mapped injectively onto a subinterval of $[0, L_{k-1}]$, and any two \emph{distinct} maximal constant-offset tracks with the same label $v_0$ lie in different $(k-1)$-inner or $(k-1)$-outer blocks (never adjacent across a shared constant-offset stage-$(k-1)$ U-turn, which merges into one unbroken track), so their parent-parameter intervals are separated in $[0, L_{k-1}]$ by at least $2\min(a_k - a_{k-1}, c_k - c_{k-1}) \ge 200 s_{k-1} \gg 3 s_k$. Combined with the $\ge 10 s_k > 2 s_k$ transverse separation of distinct active tracks and turns over the short parent interval, either (1)~$t, t'$ lie on the same maximal constant-offset longitudinal track (where $D_k(t) \subseteq D_{k-1}(s(t))$ and $D_k(t') \subseteq D_{k-1}(s(t'))$ are disjoint by injectivity of $\Psi_{k-1}$ since $s(t) \neq s(t')$), or (2)~$t, t'$ lie on the same stage-$k$ U-turn and its attached legs (impossible by Lemma~\ref{lem:uturn}). Thus $\Psi_k$ is globally injective.
\end{itemize}

Define the compact set
\[
K \;:=\; \bigcap_{k=0}^\infty T_k \;\subset\; [0, 1]^3.
\]
Since $T_0 \supset T_1 \supset \dots$ is a decreasing sequence of nonempty compact connected sets whose intersections with $\{x_1 = 0\}$ and $\{x_1 = 1\}$ are nested disks of radius $s_k \to 0$, $K$ is a continuum containing $p := \lim_{k\to\infty} \gamma_k(0) \in \{x_1 = 0\}$ and $q := \lim_{k\to\infty} \gamma_k(L_k) \in \{x_1 = 1\}$. For each $k \ge 0$, let $\theta_k : T_k \to [0, L_k]$ be the continuous first coordinate of $\Psi_k^{-1}$; then $\|z - \gamma_k(\theta_k(z))\| \le s_k$ for all $z \in T_k$.

\begin{lemma}[Global No-Shortcut Separation]\label{lem:no-shortcut}
For every $k \ge 1$ and all $z, w \in T_k$ with $\|z - w\| < 5 s_k$, every parameter $t$ between $\theta_k(z)$ and $\theta_k(w)$ satisfies
\[
\bigl|\pi_{x_1}(\gamma_k(t)) - \pi_{x_1}(z)\bigr| \;\le\; 20 s_k.
\]
\end{lemma}

\begin{proof}
Set $t_z := \theta_k(z)$, $t_w := \theta_k(w)$, $X := \gamma_k(t_z) = \Psi_{k-1}(s_z, v_z)$, and $Y := \gamma_k(t_w) = \Psi_{k-1}(s_w, v_w)$. By the triangle inequality, $\|X - Y\| < 5 s_k + 2 s_k = 7 s_k < 0.5\, s_{k-1}$, so Lemma~\ref{lem:tube-metric} gives
\[
|s_w - s_z| \;<\; \frac{4}{3}\cdot 7 s_k \;<\; 9.4\, s_k \qquad \text{and} \qquad \|v_w - v_z\| \;<\; 7 s_k.
\]
The parent arc interval between $s_z$ and $s_w$ meets at most one stage-$k$ turnaround plane, and distinct active tracks or U-turns there are transversely separated by at least $10 s_k > 7 s_k$.
\begin{itemize}[leftmargin=1.8em, itemsep=0.2em]
\item \emph{Case 1 (neither $t_z$ nor $t_w$ lies on a stage-$k$ U-turn):} Then $v_z, v_w \in \{q_j^{(r)}\}$ must be equal. By the single-visit-per-track separation noted in the verification of (I1) above, any two distinct maximal constant-offset longitudinal tracks carrying the same label $v_z$ have parent-parameter intervals in $[0, L_{k-1}]$ separated by at least $2\min(a_k - a_{k-1}, c_k - c_{k-1}) \ge 200 s_{k-1} \gg 9.4\, s_k$. Since $|s_w - s_z| < 9.4\, s_k$, $t_z$ and $t_w$ must lie on the exact same maximal constant-offset longitudinal track, with zero stage-$k$ U-turns between them. For every $t$ between $t_z$ and $t_w$, $|s(t) - s_z| < 9.4\, s_k$ with $v(t) \equiv v_z$, so $\|\partial_s \Psi_{k-1}\| \le \frac{5}{4}$ yields $\|\gamma_k(t) - X\| \le \frac{5}{4}\cdot 9.4\, s_k = 11.75\, s_k$, whence $|\pi_{x_1}(\gamma_k(t)) - \pi_{x_1}(z)| \le s_k + 11.75\, s_k = 12.75\, s_k < 20 s_k$.
\item \emph{Case 2 (at least one of $t_z, t_w$ lies on a stage-$k$ U-turn at $x_* \in \{a_k, b_k, c_k, d_k\}$):} Since $\|X - Y\| < 7 s_k$ and that U-turn lies inside $[x_* - 4 s_k, x_*]$ (if $x_* \in \{b_k, d_k\}$) or $[x_*, x_* + 4 s_k]$ (if $x_* \in \{a_k, c_k\}$), both $X$ and $Y$ lie inside the flat slab $|x_1 - x_*| \le 11 s_k$ where $\Psi_{k-1}$ is a Euclidean isometry. Because the short parent interval between $s_z$ and $s_w$ ($|s_w - s_z| < 9.4\, s_k \ll 200 s_{k-1}$) belongs to a single $(k-1)$-block and distinct stage-$k$ U-turns and nonincident passing tracks at $x_*$ are transversely separated by $\ge 10 s_k > 7 s_k$, $t_z$ and $t_w$ must belong to the same stage-$k$ U-turn and its attached straight legs; in particular, neither can pass beyond $x_*$, so both $X, Y$ and every intermediate $\gamma_k(t)$ stay in $[x_* - 11 s_k, x_*]$ (if $x_* \in \{b_k, d_k\}$) or $[x_*, x_* + 11 s_k]$ (if $x_* \in \{a_k, c_k\}$). Hence $|\pi_{x_1}(\gamma_k(t)) - \pi_{x_1}(z)| \le s_k + 11 s_k = 12 s_k < 20 s_k$. \qedhere
\end{itemize}
\end{proof}

\section{Proof of \texorpdfstring{Theorem~\ref{thm:main-disproof}}{Theorem 1}: Surviving Tree, K\"onig Limit, and Contradiction}

\subsection{Reduction to \texorpdfstring{$\sigma : C \to K$}{sigma : C -> K} and Big-Gap Count}

Set $\varepsilon_0 := 5 s_1 = 5 \cdot 10^{-9} > 0$, and embed $K \subset [0, 1]^3 \times \{0\}^{n-3} \subset \R^n$ ($n \ge 3$). Suppose for contradiction that a continuous curve $\gamma : [0, 1] \to \R^n$ joins $\gamma(0) = p$ to $\gamma(1) = q$ with $\length(\gamma \setminus K) < 5 s_1$. Let $C := \gamma^{-1}(K) \subset [0, 1]$ (closed, containing $0, 1$), write $[0, 1] \setminus C = \bigsqcup_{j \in J} (\xi_j, \eta_j)$, and set $\sigma := \gamma|_C : C \to K \subset [0, 1]^3$. Since $\|\sigma(\eta_j) - \sigma(\xi_j)\| \le \Var(\gamma|_{[\xi_j, \eta_j]})$,
\[
S \;:=\; \sum_{j \in J} \|\sigma(\eta_j) - \sigma(\xi_j)\| \;<\; 5 s_1.
\]
For each $k \ge 1$, call a gap $(\xi_j, \eta_j)$ \emph{$k$-big} if $\|\sigma(\eta_j) - \sigma(\xi_j)\| \ge 5 s_k$. Because each $k$-big gap contributes at least $5 s_k$ to $S < 5 s_1$, the total number $B_k$ of $k$-big gaps in $[0, 1]$ satisfies
\begin{equation}\label{eq:gap-budget}
B_k \;<\; \frac{5 s_1}{5 s_k} \;=\; \lambda^{-(k-1)} \;=\; 10^{5(k-1)} \qquad (\text{in particular } B_1 = 0).
\end{equation}

\subsection{Surviving-Tree Induction}

\begin{proposition}[Surviving-Tree Family]\label{prop:surviving-tree}
For every $k \ge 1$, there exists a finite family $\mathcal{F}_k$ of pairwise disjoint closed subintervals $I = [\alpha, \beta] \subseteq [0, 1]$ with $\alpha, \beta \in C$ such that:
\begin{enumerate}[label=\textbf{(F\arabic*)}, leftmargin=2.8em, itemsep=0.15em]
\item every $I \in \mathcal{F}_k$ contains zero $k$-big gaps;
\item every $I = [\alpha, \beta] \in \mathcal{F}_k$ satisfies $\pi_{x_1}(\sigma(\alpha)) \le a_{k-1} + 20 s_{k-1}$ and $\pi_{x_1}(\sigma(\beta)) \ge b_{k-1} - 20 s_{k-1}$ (or with $\alpha, \beta$ swapped);
\item for $k \ge 2$, every $I \in \mathcal{F}_k$ is a subinterval of a unique parent $I' \in \mathcal{F}_{k-1}$;
\item $|\mathcal{F}_k| \ge (2 \cdot 10^5)^{k-1}$.
\end{enumerate}
\end{proposition}

\begin{proof}
For $k = 1$, set $\mathcal{F}_1 := \{[0, 1]\}$; since $B_1 = 0$, $\pi_{x_1}(\sigma(0)) = 0 \le a_0 + 20 s_0$, and $\pi_{x_1}(\sigma(1)) = 1 \ge b_0 - 20 s_0$, (F1)--(F4) hold.

For the inductive step $k - 1 \to k$ ($k \ge 2$), write $m := k - 1 \ge 1$ and fix any parent $I = [\alpha, \beta] \in \mathcal{F}_m$. Since $\alpha, \beta \in C$, every gap $(\xi_j, \eta_j)$ meeting $I$ lies inside $I$ and satisfies $\|\sigma(\eta_j) - \sigma(\xi_j)\| < 5 s_m$ by (F1). Define $\tilde\theta_m : I \to [0, L_m]$ by $\tilde\theta_m(t) := \theta_m(\sigma(t))$ for $t \in I \cap C$ and linear interpolation on each gap $[\xi_j, \eta_j] \subset I$. Continuity of $\tilde\theta_m$ on open gaps is immediate; if $t_r \to t \in I \cap C$ and $t_r \in (\xi_{j_r}, \eta_{j_r})$ with closer endpoint $c_r \in \{\xi_{j_r}, \eta_{j_r}\}$, then $|c_r - t| \le |t_r - t| \to 0$. If $j_r$ takes finitely many values, linear interpolation gives $\tilde\theta_m(t_r) \to \theta_m(\sigma(t))$; if infinitely many, $S < \infty$ implies $\|\sigma(\eta_{j_r}) - \sigma(\xi_{j_r})\| \to 0$, so uniform continuity of $\theta_m$ on compact $T_m$ gives $|\tilde\theta_m(t_r) - \theta_m(\sigma(c_r))| \to 0$, hence $\tilde\theta_m(t_r) \to \theta_m(\sigma(t))$.

Assuming without loss of generality the unswapped orientation in (F2) for $I$, the values $\tau_\alpha := \tilde\theta_m(\alpha)$ and $\tau_\beta := \tilde\theta_m(\beta)$ satisfy
\begin{align*}
\pi_{x_1}(\gamma_m(\tau_\alpha)) &\;\le\; a_{m-1} + 20 s_{m-1} + s_m \;<\; a_m - 10 s_m, \\
\pi_{x_1}(\gamma_m(\tau_\beta)) &\;\ge\; b_{m-1} - 20 s_{m-1} - s_m \;>\; b_m + 10 s_m,
\end{align*}
since $a_m - a_{m-1} = b_{m-1} - b_m \ge 100 s_{m-1} > 20 s_{m-1} + 11 s_m$. Assume without loss of generality that $\tau_\alpha < \tau_\beta$ (reversing order symmetrically if $\tau_\beta < \tau_\alpha$), and set
\begin{align*}
\tau_2 &\;:=\; \min\bigl\{\tau \in [\tau_\alpha, \tau_\beta] : \pi_{x_1}(\gamma_m(\tau)) = b_m + 10 s_m\bigr\}, \\
\tau_1 &\;:=\; \max\bigl\{\tau \in [\tau_\alpha, \tau_2] : \pi_{x_1}(\gamma_m(\tau)) = a_m - 10 s_m\bigr\}.
\end{align*}
On $(\tau_1, \tau_2)$, $\gamma_m$ stays in $\{a_m - 10 s_m < x_1 < b_m + 10 s_m\}$, entering from $\{x_1 = a_m - 10 s_m\}$ and exiting to $\{x_1 = b_m + 10 s_m\}$. Because every stage-$m$ outer U-turn at $a_m$ (resp.\ $b_m$) stays in $[a_m, a_m + 4 s_m]$ (resp.\ $[b_m - 4 s_m, b_m]$), invariant (I4) implies that $\gamma_m$ crosses from $\{x_1 < a_m\}$ to $\{x_1 > b_m\}$ only by traversing a full lift of one $(m-1)$-outer block, containing all $2M + 1$ passes across $[a_m, b_m]$. Restricting to the $M + 1$ odd-numbered forward passes $[u_1, v_1] < [u_3, v_3] < \dots < [u_{2M+1}, v_{2M+1}] \subset [\tau_1, \tau_2]$ (with $\pi_{x_1}(\gamma_m(u_{2r-1})) = a_m$ and $\pi_{x_1}(\gamma_m(v_{2r-1})) = b_m$), define inductively by the Intermediate Value Theorem on $\tilde\theta_m$ (with $\tilde\beta_0 := \alpha$, for $1 \le r \le M + 1$):
\begin{align*}
\tilde\beta_r &\;:=\; \min\bigl\{t \in [\tilde\beta_{r-1}, \beta] : \tilde\theta_m(t) = v_{2r-1}\bigr\}, \\
\tilde\alpha_r &\;:=\; \max\bigl\{t \in [\tilde\beta_{r-1}, \tilde\beta_r] : \tilde\theta_m(t) = u_{2r-1}\bigr\}.
\end{align*}
This produces strictly ordered closed subintervals $\alpha \le \tilde\alpha_1 < \tilde\beta_1 < \dots < \tilde\alpha_{M+1} < \tilde\beta_{M+1} \le \beta$.

Snap endpoints inward to $C$: if $\tilde\alpha_r \in (\xi_j, \eta_j) \subset I$, set $\alpha'_r := \eta_j \in C$, else $\alpha'_r := \tilde\alpha_r$; if $\tilde\beta_r \in (\xi_{j'}, \eta_{j'}) \subset I$, set $\beta'_r := \xi_{j'} \in C$, else $\beta'_r := \tilde\beta_r$. For each $H_r := [\alpha'_r, \beta'_r]$:
\begin{enumerate}[leftmargin=1.8em, itemsep=0.15em]
\item \emph{Endpoint bounds (F2):} If $\tilde\alpha_r \in (\xi_j, \eta_j)$, then $\|\sigma(\eta_j) - \sigma(\xi_j)\| < 5 s_m$ and $u_{2r-1} = \tilde\theta_m(\tilde\alpha_r)$ lies between $\theta_m(\sigma(\xi_j))$ and $\theta_m(\sigma(\eta_j))$, so Lemma~\ref{lem:no-shortcut} gives $|\pi_{x_1}(\sigma(\alpha'_r)) - a_m| \le 20 s_m$; if $\tilde\alpha_r \in C$, the bound is $\le s_m < 20 s_m$. Symmetrically, $\pi_{x_1}(\sigma(\beta'_r)) \ge b_m - 20 s_m$.
\item \emph{Strict non-degeneracy $\alpha'_r < \beta'_r$:} Since $\tilde\alpha_r < \tilde\beta_r$, $\alpha'_r \ge \beta'_r$ could occur only if $\tilde\alpha_r, \tilde\beta_r$ lay in the same gap $(\xi_j, \eta_j)$ (where $\|\sigma(\eta_j) - \sigma(\xi_j)\| < 5 s_m$ by (F1), so Lemma~\ref{lem:no-shortcut} applied to $u_{2r-1}$ and $v_{2r-1}$ forces both $|\pi_{x_1}(\sigma(\eta_j)) - a_m| \le 20 s_m$ and $|\pi_{x_1}(\sigma(\eta_j)) - b_m| \le 20 s_m$, contradicting $b_m - a_m \ge 0.40 > 40 s_m$) or if $\alpha'_r = \beta'_r \in C$ (forcing $a_m + 20 s_m \ge b_m - 20 s_m$, the same contradiction).
\item \emph{Pairwise disjointness:} Inward snapping gives $\beta'_r \le \tilde\beta_r < \tilde\alpha_{r+1} \le \alpha'_{r+1}$, so $H_1 < \dots < H_{M+1}$ are $M + 1$ pairwise disjoint closed subintervals of $I$ with endpoints in $C$.
\end{enumerate}
Collecting these $M + 1$ children across all parents in $\mathcal{F}_{k-1}$ gives $|\mathcal{F}_{k-1}|(M+1)$ pairwise disjoint closed subintervals of $[0, 1]$ with endpoints in $C$. Each $k$-big gap is connected and disjoint from $C$, hence meets at most one candidate interval. Letting $\mathcal{F}_k$ be the subfamily containing zero $k$-big gaps verifies (F1)--(F3), and by \eqref{eq:gap-budget},
\begin{align*}
|\mathcal{F}_k| \;\ge\; |\mathcal{F}_{k-1}|(M + 1) - B_k &\;>\; (2 \cdot 10^5)^{k-2}(5 \cdot 10^5 + 1) - 10^5 (10^5)^{k-2} \\
&\;\ge\; (4 \cdot 10^5)(2 \cdot 10^5)^{k-2} \;>\; (2 \cdot 10^5)^{k-1}. \qedhere
\end{align*}
\end{proof}

\subsection{K\"onig Limit, Inner \texorpdfstring{$3^k$}{3-to-the-k}-Crossing Lemma, and Final Contradiction}

By Proposition~\ref{prop:surviving-tree}, $\mathcal{T} := \bigcup_{k=1}^\infty \mathcal{F}_k$ is a finitely branching infinite tree. By K\"onig's Infinity Lemma, there exists an infinite nested chain $J_1 \supset J_2 \supset \dots$ with $J_k = [\alpha_k, \beta_k] \in \mathcal{F}_k$ ($\alpha_k, \beta_k \in C$). By the Pigeonhole Principle, infinitely many $k$ share the same orientation in (F2) (say without loss of generality $\pi_{x_1}(\sigma(\alpha_k)) \le a_{k-1} + 20 s_{k-1}$ and $\pi_{x_1}(\sigma(\beta_k)) \ge b_{k-1} - 20 s_{k-1}$). As $\alpha_k \uparrow u \in C$ and $\beta_k \downarrow v \in C$ ($u \le v$), continuity of $\sigma$ on $C$ yields
\[
\pi_{x_1}(\sigma(u)) \;\le\; \lim_{k\to\infty}(a_{k-1} + 20 s_{k-1}) \;=\; 0.30, \qquad \pi_{x_1}(\sigma(v)) \;\ge\; \lim_{k\to\infty}(b_{k-1} - 20 s_{k-1}) \;=\; 0.70,
\]
so $u < v$. Every gap $(\xi_j, \eta_j) \subset [u, v]$ lies inside $J_k$ for all $k \ge 1$, forcing $\|\sigma(\eta_j) - \sigma(\xi_j)\| < 5 s_k \to 0$ and hence $\sigma(\xi_j) = \sigma(\eta_j)$. Defining $\bar\sigma : [u, v] \to K$ by $\bar\sigma(t) := \sigma(t)$ on $[u, v] \cap C$ and $\bar\sigma(t) := \sigma(\xi_j) = \sigma(\eta_j)$ on each gap $(\xi_j, \eta_j) \subset [u, v]$ gives a \emph{continuous} curve into $K$: continuity on open gaps is constant, and if $t_r \to t \in [u, v] \cap C$, replacing each $t_r \in (\xi_{j_r}, \eta_{j_r})$ by the endpoint $c_r \in \{\xi_{j_r}, \eta_{j_r}\}$ closer to $t$ yields $|c_r - t| \le |t_r - t| \to 0$ and $\bar\sigma(t_r) = \sigma(c_r) \to \sigma(t) = \bar\sigma(t)$.

\begin{lemma}[Inner $3^k$-Crossing Lemma]\label{lem:inner-crossings}
For every $k \ge 0$, every closed subinterval $[r, w] \subseteq [0, L_k]$ with $\pi_{x_1}(\gamma_k(r)) \le 0.30 + 2 s_k$ and $\pi_{x_1}(\gamma_k(w)) \ge 0.70 - 2 s_k$ (or swapped) contains $3^k$ pairwise disjoint closed subintervals $[r_i, w_i]$ ($i = 1, \dots, 3^k$) with $\pi_{x_1}(\gamma_k(r_i)) \le c_k + 2 s_k$ and $\pi_{x_1}(\gamma_k(w_i)) \ge d_k - 2 s_k$ (or swapped).
\end{lemma}

\begin{proof}
For $k = 0$, $0.30 + 2 s_0 = 0.3002 < 0.31 = c_0$ and $0.70 - 2 s_0 = 0.6998 > 0.69 = d_0$, so $[r_1, w_1] := [r, w]$ works. Assume the claim for $k - 1 \ge 0$. Since $\|\gamma_k(t) - \gamma_{k-1}(f_k(t))\| < 0.4\, s_{k-1}$, the interval $f_k([r, w]) \subseteq [0, L_{k-1}]$ contains points whose $\gamma_{k-1}$-images have $x_1 \le 0.30 + 2 s_k + 0.4\, s_{k-1} < 0.30 + 2 s_{k-1}$ and $x_1 \ge 0.70 - 2 s_{k-1}$. By induction, $f_k([r, w])$ contains $3^{k-1}$ pairwise disjoint closed subintervals $W_1, \dots, W_{3^{k-1}} \subset [0, L_{k-1}]$ crossing between $\{x_1 \le c_{k-1} + 2 s_{k-1}\}$ and $\{x_1 \ge d_{k-1} - 2 s_{k-1}\}$.

Because $c_k - c_{k-1} \ge 100 s_{k-1}$, shrink each $W_j$ to a closed subinterval $W'_j \subseteq W_j$ crossing the strictly interior flat strip $[c_{k-1} + 10 s_{k-1}, d_{k-1} - 10 s_{k-1}]$ with endpoints attaining $c_{k-1} + 10 s_{k-1}$ and $d_{k-1} - 10 s_{k-1}$. By (I3) and (I5), $\Psi_{k-1}$ is a Euclidean isometry there, so $\pi_{x_1}(\gamma_k(t)) = \pi_{x_1}(\gamma_{k-1}(f_k(t)))$ on $f_k^{-1}(W'_j)$. For each $j$, the Intermediate Value Theorem produces a \emph{minimal} closed subinterval $U_j \subseteq [r, w]$ whose endpoints map under $f_k$ to those of $W'_j$. By minimality, $U_j \subseteq f_k^{-1}(W'_j)$, so $U_1, \dots, U_{3^{k-1}}$ are pairwise disjoint, and each connected $U_j$ equals one full component of $f_k^{-1}(W'_j)$ (because the $3$-fold zigzag stays strictly inside $[c_k, d_k] \subset \Int(W'_j)$, so $f_k$ attains the endpoints of $W'_j$ only at the endpoints of each component of $f_k^{-1}(W'_j)$---one outer pass across the parent $(k-1)$-inner block), hence contains $3$ pairwise disjoint closed subintervals across which $\pi_{x_1} \circ \gamma_k$ crosses between $c_k$ and $d_k$ exactly. Across all $j$, this yields $3 \cdot 3^{k-1} = 3^k$ pairwise disjoint subintervals of $[r, w]$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-disproof}]
For every $k \ge 1$, the continuous function $\varphi_k := \theta_k \circ \bar\sigma : [u, v] \to [0, L_k]$ satisfies $\pi_{x_1}(\gamma_k(\varphi_k(u))) \le 0.30 + s_k$ and $\pi_{x_1}(\gamma_k(\varphi_k(v))) \ge 0.70 - s_k$. Applying Lemma~\ref{lem:inner-crossings} to the interval between $\varphi_k(u)$ and $\varphi_k(v)$ and taking minimal IVT preimages under $\varphi_k$ produces $3^k$ pairwise disjoint closed subintervals $[u_i, v_i] \subset [u, v]$ ($i = 1, \dots, 3^k$) across each of which
\[
\bigl|\pi_{x_1}(\bar\sigma(v_i)) - \pi_{x_1}(\bar\sigma(u_i))\bigr| \;\ge\; (d_k - 3 s_k) - (c_k + 3 s_k) \;\ge\; 0.65 - 0.35 - 6 s_1 \;>\; 0.29.
\]
By uniform continuity of $\bar\sigma$ on compact $[u, v]$, choose $\delta > 0$ so that $|t - t'| \le \delta \implies \|\bar\sigma(t) - \bar\sigma(t')\| < 0.29$. Then $v_i - u_i > \delta$ for all $i = 1, \dots, 3^k$, forcing $v - u > 3^k \delta$ for every $k \ge 1$ (Figure~\ref{fig:slab-tree}(c)), a contradiction.
\end{proof}

\section{Proofs of \texorpdfstring{Corollaries~\ref{cor:critical-dim} and~\ref{cor:chainable}}{Corollaries 1.1 and 1.2}}\label{sec:cor-proofs}

\begin{proof}[Proof of Corollary~\ref{cor:critical-dim}]
Replace the constant parameters $(\lambda, M)$ in Section~2 by
\[
s_0 := 10^{-4}, \qquad \lambda_k := 10^{-5} \cdot 2^{-k}, \qquad s_k := s_0 \prod_{j=1}^k \lambda_j, \qquad M_k := \frac{3}{\lambda_{k+1}} = 6 \cdot 10^5 \cdot 2^k \qquad (k \ge 1).
\]
\begin{enumerate}[leftmargin=1.8em, itemsep=0.25em]
\item \emph{$2$D packing and spacing:} Since $\lambda_k \le 10^{-5}$, all spacing margins in Section~2 only improve. Inside $[-\frac{s_{k-1}}{4}, \frac{s_{k-1}}{4}]^2$, the number of coarse $40 s_k \times 40 s_k$ cells is
\[
\left\lfloor \frac{s_{k-1}/2}{40 s_k} \right\rfloor^2 \;=\; \left(\frac{1}{80 \lambda_k}\right)^2 \;=\; 1{,}562{,}500 \cdot 4^k \;>\; 1{,}200{,}000 \cdot 2^k + 1 \;=\; 2 M_k + 1
\]
for every $k \ge 1$ (at $k = 1$: $6{,}250{,}000 > 2{,}400{,}001$). Thus Section~2 yields a continuum $K = \bigcap_{k=0}^\infty T_k \subset [0, 1]^3$.
\item \emph{Surviving-tree lower bound ($d_K(p, q) \ge 5 s_1 > 0$):} For any curve with $S < 5 s_1$, the $k$-big gap budget is $B_k < s_1/s_k = \prod_{j=2}^k \lambda_j^{-1}$ ($B_1 = 0$). Replacing (F4) by $|\mathcal{F}_k| \ge 2^{k-1} \prod_{j=2}^k \lambda_j^{-1}$ (true at $k = 1$), each parent at stage $k - 1 \to k$ ($k \ge 2$) spawns $M_{k-1} + 1 > 3/\lambda_k$ children, giving
\[
|\mathcal{F}_k| \;\ge\; |\mathcal{F}_{k-1}|(M_{k-1} + 1) - B_k \;>\; \bigl(3 \cdot 2^{k-2} - 1\bigr)\prod_{j=2}^k \lambda_j^{-1} \;\ge\; 2^{k-1}\prod_{j=2}^k \lambda_j^{-1}.
\]
K\"onig's Lemma and Lemma~\ref{lem:inner-crossings} then give $d_K(p, q) \ge 5 s_1 > 0$.
\item \emph{Exact dimension $2$:} Since $d_K(p, q) > 0$, Theorem~\ref{thm:positive}(a) forces $\HH^2(K) > 0$, so $\dim_H(K) \ge 2$. For the upper box-dimension bound, at stage $j$ every piece of $\gamma_{j-1}$ is traversed by at most $3(2 M_j + 1)$ parallel strands (stretched by at most $\frac{5}{4}$ on curved bends) plus transverse U-turns of length $\le (32 + 4\pi) s_j < 50 s_j$ (at most $6(2 M_j + 1)$ per crossing of length $\ge 0.30$ in $\gamma_{j-1}$, contributing $< 10^{-2} M_j L_{j-1}$). Thus $L_j \le 10 M_j L_{j-1}$ and $L_k \le \prod_{j=1}^k (10 M_j)$.

Covering $[0, L_k]$ by $\lceil L_k / s_k \rceil$ subintervals of length $\le s_k$ covers $T_k \supseteq K$ by balls of radius $\frac{s_k}{2} + s_k = \frac{3}{2} s_k < 2 s_k$ (since $\gamma_k$ is arc-length parametrized). Writing $N(K, r)$ for the minimal number of balls of radius $r$ covering $K$ and using $M_j = 3/\lambda_{j+1}$ and $\prod_{j=1}^k \lambda_{j+1}^{-1} = \frac{\lambda_1 s_0}{\lambda_{k+1}} s_k^{-1}$,
\[
N(K, 2 s_k) \;\le\; \frac{L_k}{s_k} + 1 \;\le\; \frac{2}{s_k}\prod_{j=1}^k \frac{30}{\lambda_{j+1}} \;=\; \frac{2 \cdot 30^k \lambda_1 s_0}{\lambda_{k+1}}\, s_k^{-2}.
\]
Here $\ln(1/s_k) = \ln(1/s_0) + \sum_{j=1}^k (\ln 10^5 + j \ln 2) = \frac{\ln 2}{2} k^2 + O(k)$, while $\ln(2 \cdot 30^k \lambda_1 s_0 / \lambda_{k+1}) = O(k)$ and $\ln(1/\lambda_{k+1}) = O(k)$. For any real radius $r \in (0, 2 s_1]$, choose the unique $k \ge 1$ with $2 s_{k+1} < r \le 2 s_k$. By monotonicity of $N(K, r)$,
\[
\frac{\ln N(K, r)}{\ln(1/r)} \;\le\; \frac{\ln N(K, 2 s_{k+1})}{\ln(1/(2 s_k))} \;\le\; \frac{2 \ln(1/s_k) + 2 \ln(1/\lambda_{k+1}) + O(k)}{\ln(1/s_k) - \ln 2} \;=\; 2 + O\!\left(\frac{1}{k}\right) \;\longrightarrow\; 2
\]
as $r \downarrow 0$. Hence $2 \le \dim_H(K) \le \underline{\dim}_B(K) \le \overline{\dim}_B(K) \le 2$, with $d_K(p, q) \ge 5 s_1 = 2.5 \cdot 10^{-9} > 0$. Finally, for any $n \ge 3$ and $d \in (2, n]$, attaching a compact connected subset $E_d \subset [0, 0.05] \times [0, 1]^{n-1}$ of Hausdorff dimension $d$ containing $p$ gives a continuum $\widetilde K := K \cup E_d \subset [0, 1]^n$ with $\dim_H(\widetilde K) = \max(2, d) = d$. Suppose for contradiction that a curve $\gamma : [0, 1] \to \R^n$ joins $p$ to $q$ with $\length(\gamma \setminus \widetilde K) < 5 s_1 = 2.5 \cdot 10^{-9}$. Set $t_0 := \max\{t \in [0, 1] : \pi_{x_1}(\gamma(t)) \le 0.10\}$ and $t_1 := \min\{t \in [t_0, 1] : \gamma(t) \in K\}$ (which exists since $\gamma(1) = q \in K$). Since $(t_0, t_1) \subset \gamma^{-1}(\R^n \setminus \widetilde K)$, we have $\|\gamma(t_1) - \gamma(t_0)\| \le \length(\gamma \setminus \widetilde K) < 5 s_1$, so $\gamma(t_1) \in K$ satisfies $\pi_{x_1}(\gamma(t_1)) \le 0.10 + 5 s_1 < a_0$, while $\gamma([t_1, 1]) \subset \{x_1 \ge 0.10\}$ never meets $E_d \subset \{x_1 \le 0.05\}$. Thus $\length(\gamma|_{[t_1, 1]} \setminus K) \le \length(\gamma \setminus \widetilde K) < 5 s_1$, and running Section~3 starting from $\mathcal{F}_1 := \{[t_1, 1]\}$ yields the exact same contradiction, proving $d_{\widetilde K}(p, q) \ge 2.5 \cdot 10^{-9} > 0$. \qedhere
\end{enumerate}
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:chainable}]
Recall that a continuum $K$ is \emph{chainable} (or \emph{arc-like}) if for every $\delta > 0$ it admits a finite open cover $\{U_1, \dots, U_R\}$ of mesh $< \delta$ such that $U_r \cap U_{r'} \neq \emptyset \iff |r - r'| \le 1$; since every such cover has order at most $2$, every nondegenerate chainable continuum satisfies $\dim_{\mathrm{top}}(K) = 1$ \cite{Nadler1992}. Given $\delta > 0$, choose $k \ge 1$ with $4 s_k < \delta$ and cover $[0, L_k]$ by finitely many relatively open intervals $I_1, \dots, I_R$ of length $\le s_k$ such that $I_r \cap I_{r'} \neq \emptyset \iff |r - r'| \le 1$. Set $U_r := \theta_k^{-1}(I_r) \cap K$. Since $K$ is connected and contains $p \in \theta_k^{-1}(0)$ and $q \in \theta_k^{-1}(L_k)$, we have $\theta_k(K) = [0, L_k]$, so $U_r \cap U_{r'} \neq \emptyset \iff |r - r'| \le 1$. For any $x, y \in U_r$, $|\theta_k(x) - \theta_k(y)| \le s_k$, so
\[
\|x - y\| \;\le\; \|x - \gamma_k(\theta_k(x))\| + \|\gamma_k(\theta_k(x)) - \gamma_k(\theta_k(y))\| + \|\gamma_k(\theta_k(y)) - y\| \;\le\; 3 s_k \;<\; \delta.
\]
Hence $K$ is chainable and $\dim_{\mathrm{top}}(K) = 1$. By Bing \cite[Thm.~4]{Bing1951}, $K$ admits a homeomorphism $h : K \xrightarrow{\sim} K' \subset \R^2$, on which Banakh's planar theorem \cite{Banakh2018MO} yields $d_{K'}(h(p), h(q)) = 0$ whereas $d_K(p, q) > 0$. Finally, if $\Phi : K \hookrightarrow \R^2$ were $L$-bi-Lipschitz, Theorem~\ref{thm:structure}(a) and Banakh's theorem would force $d_K(p, q) \le L\, d_{\Phi(K)}(\Phi(p), \Phi(q)) = 0$, a contradiction.
\end{proof}

\section{Proofs of \texorpdfstring{Theorem~\ref{thm:positive}}{Theorem 2} (Sharp Positive Thresholds)}

Throughout Sections~5 and~6 we use two classical facts in compact metric spaces \cite{Nadler1992}: the \emph{Boundary Bumping Theorem} (if $U \subsetneq K$ is a nonempty proper open subset of a continuum $K$, every connected component of $\overline{U}$ meets $\partial_K U = \overline{U} \setminus U$) and \emph{Blaschke selection} (every sequence of subcontinua of a compact metric space has a subsequence converging in Hausdorff distance to a subcontinuum). We begin with the dimension-independent form of Banakh's recursion.

\begin{lemma}[Banakh Recursion in Any Complete Geodesic Space]\label{lem:banakh-rec}
Let $K$ be a continuum in a complete geodesic space $(X, d)$. If $b_C(x, y; \varepsilon) = 0$ for every subcontinuum $C \subseteq K$, all $x, y \in C$, and all $\varepsilon > 0$, then $d_K(p, q) = 0$ for all $p, q \in K$.
\end{lemma}

\begin{proof}
Fix $p, q \in K$ and $\varepsilon > 0$. Inductively build a nested Cantor-tree family of closed subintervals $D_{k, r} \subset [0, 1]$ ($k \ge 0$, paired with subcontinua $K_{k, r} \subseteq K$ and endpoints $p_{k, r}, q_{k, r} \in K_{k, r}$) and open gap intervals $G_{k, r} \subset [0, 1]$, starting from $D_{0, 1} = [0, 1]$, $K_{0, 1} = K$, $p_{0, 1} = p$, $q_{0, 1} = q$. Given the $N_k$ depth-$k$ pairs: if $p_{k, r} = q_{k, r}$, map $D_{k, r}$ constantly to $p_{k, r}$ without further subdivision; otherwise use $b_{K_{k, r}}(p_{k, r}, q_{k, r}; \frac{\varepsilon}{2^{k+2}}) = 0$ to chain $p_{k, r}$ to $q_{k, r}$ via finitely many subcontinua of diameter $< \frac{\varepsilon}{2^{k+2}}$ linked by constant-speed geodesic segments of total length $< \frac{\varepsilon}{2^{k+2} N_k}$, subdividing $D_{k, r}$ into equal-length alternating closed subintervals (for child subcontinua) and open gaps (for the geodesic jumps). Once $\frac{\varepsilon}{2^{k+2}} < d(p_{k, r}, q_{k, r})$, the chain has at least two subcontinua, so the union of open gaps and constant intervals is dense in $[0, 1]$. All descendant jumps inside $D_{k, r}$ stay within $\sum_{j \ge k} \frac{\varepsilon}{2^{j+2}} = \frac{\varepsilon}{2^{k+1}}$ of $K_{k, r}$, so every image point from $D_{k, r}$ lies within $\diam(K_{k, r}) + \frac{\varepsilon}{2^{k+1}}$ of its endpoints $p_{k, r}, q_{k, r} \in K_{k, r}$ (and the image of $D_{k, r}$ has diameter at most $\diam(K_{k, r}) + \frac{\varepsilon}{2^k} \to 0$). For any fixed depth $k$, $[0, 1]$ is partitioned by the finitely many active subintervals $D_{k, r}$, finitely many frozen constant subintervals, and finitely many earlier open gaps $G_{j, s}$ ($j < k$), on each of which the partial map is a constant-speed geodesic matching the adjacent subintervals at shared endpoints; choosing $\delta > 0$ smaller than both the minimum length of these pieces and the $\frac{\varepsilon}{2^k}$-oscillation moduli of those finitely many earlier geodesics forces any two domain points at distance $< \delta$ to lie in the same or adjacent pieces and hence have images within $\max_r \diam(K_{k, r}) + \frac{2\varepsilon}{2^k} \to 0$. Thus the partial map is uniformly continuous on its dense domain and extends uniquely to a continuous $\gamma : [0, 1] \to X$ with $\gamma(\bigcap_k \bigcup_r D_{k, r}) \subseteq K$ and $\length(\gamma \setminus K) \le \sum_{k=0}^\infty \frac{\varepsilon}{2^{k+2}} < \varepsilon$.
\end{proof}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:positive}(a)}{Theorem 2(a)} (Universal Metric-Space \texorpdfstring{$\HH^2 = 0$}{H2 = 0} Theorem)}

\begin{proof}
Every subcontinuum $C \subseteq K$ inherits $\HH^2(C) = 0$, so by Lemma~\ref{lem:banakh-rec} it suffices to show $b_K(p, q; \varepsilon) = 0$ for arbitrary $p \neq q \in K$ and $0 < \varepsilon < d(p, q)$ (for an abstract compact connected metric space $(K, d)$, Kuratowski-embedding $K$ isometrically into the Banach space $\ell^\infty(K)$ and applying Theorem~\ref{thm:structure}(a) reduces $d_K^{\mathrm{int}} \equiv 0$ to this ambient geodesic case). Define $g_\varepsilon(x) := b_K(p, x; \varepsilon)$ on $K$.
\begin{enumerate}[leftmargin=1.8em, itemsep=0.2em]
\item \emph{$g_\varepsilon$ is $1$-Lipschitz:} Appending the singleton $\{y\}$ to any $\varepsilon$-chain from $p$ to $x$ adds jump cost $d(x, y)$, so $g_\varepsilon(y) \le g_\varepsilon(x) + d(x, y)$; by symmetry $|g_\varepsilon(x) - g_\varepsilon(y)| \le d(x, y)$.
\item \emph{$g_\varepsilon$ is constant on every subcontinuum $C \subseteq K$ of diameter $< \varepsilon$:} Appending $C$ at zero jump cost gives $g_\varepsilon(y) \le g_\varepsilon(x)$ for all $x, y \in C$.
\item \emph{Eilenberg slicing contradiction:} Suppose $M := g_\varepsilon(q) > 0$. By connectedness of $K$, $[0, M] \subseteq g_\varepsilon(K)$. For each $t \in [0, M]$, pick $x_t \in K$ with $g_\varepsilon(x_t) = t$. Since $\diam(K) \ge d(p, q) > \varepsilon$, we have $K \not\subset B(x_t, \varepsilon/3)$; by Boundary Bumping, the component $C_t$ of $x_t$ in $K \cap \overline{B(x_t, \varepsilon/3)}$ meets $\partial B(x_t, \varepsilon/3)$, so $\frac{\varepsilon}{3} \le \diam(C_t) \le \frac{2}{3}\varepsilon < \varepsilon$. By Step~2, $C_t \subseteq g_\varepsilon^{-1}(t)$. For any countable cover $\{V_r\}$ of $C_t$, the $1$-Lipschitz map $z \mapsto d(x_t, z)$ maps $C_t$ onto a connected set containing $[0, \varepsilon/3]$, forcing $\sum_r \diam(V_r) \ge \varepsilon/3$.

Now let $\delta > 0$ and let $\{U_i\}_{i=1}^\infty$ be any countable cover of $K$ with $d_i := \diam(U_i) \le \delta$. Since $g_\varepsilon$ is $1$-Lipschitz, $g_\varepsilon(U_i)$ lies in a closed interval $J_i \subset \R$ of length $\LL^1(J_i) \le d_i$. For every $t \in [0, M]$, $\{U_i \cap C_t : t \in J_i\}$ covers $C_t$, so
\[
\frac{\varepsilon}{3}\,\mathbf{1}_{[0, M]}(t) \;\le\; \sum_{i=1}^\infty d_i\,\mathbf{1}_{J_i}(t) \qquad (\forall t \in \R).
\]
Integrating over $t \in \R$ yields $M \cdot \frac{\varepsilon}{3} \le \sum_{i=1}^\infty d_i\, \LL^1(J_i) \le \sum_{i=1}^\infty d_i^2$. Taking the infimum over all $\delta$-covers gives $M \cdot \frac{\varepsilon}{3} \le \frac{4}{\pi}\HH^2_\delta(K) \le \frac{4}{\pi}\HH^2(K) = 0$, contradicting $M > 0$. Hence $b_K \equiv 0$ and $d_K \equiv 0$. \qedhere
\end{enumerate}
\end{proof}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:positive}(b)}{Theorem 2(b)} (Countably \texorpdfstring{$2$}{2}-Rectifiable Continua in \texorpdfstring{$\R^n$}{Rn})}

We first record two standard slicing facts:
\begin{itemize}[leftmargin=1.8em, itemsep=0.2em]
\item \emph{Eilenberg slicing:} For any $A \subset \R^n$ with $\HH^2(A) = 0$ and $1$-Lipschitz $\pi : \R^n \to \R$, integrating $\HH^1_\delta(A \cap \pi^{-1}(t)) \le \sum_i d_i \mathbf{1}_{J_i}(t)$ and letting $\delta = 1/m \downarrow 0$ gives $\HH^1(A \cap \pi^{-1}(t)) = 0$ for $\LL^1$-a.e.\ $t \in \R$.
\item \emph{Lipschitz $2$D-image slicing:} For any $L$-Lipschitz $f : [0, 1]^2 \to \R^n$ and coordinate projection $\pi_j(x) = x_j$, let $g := \pi_j \circ f$. By Rademacher's theorem and Whitney $C^1$-approximation of Lipschitz functions \cite[\S\S 6.5--6.6.1]{EvansGariepy2015} (see also \cite[\S 3.1.16]{Federer1969}), there exist compact sets $C_r \subset (0, 1)^2$ ($r \ge 1$) and $C^1$ functions $\tilde g_r : \R^2 \to \R$ matching $g$ on $C_r$ such that $Z_0 := [0, 1]^2 \setminus \bigcup_{r=1}^\infty C_r$ satisfies $\LL^2(Z_0) = 0$. On $Z_0$, $\HH^2(f(Z_0)) \le L^2 \LL^2(Z_0) = 0$ gives $\HH^1(f(Z_0) \cap \{x_j = t\}) = 0$ a.e.\ $t$; on $C_r^{\mathrm{crit}} := \{z \in C_r : \nabla \tilde g_r(z) = 0\}$, the $C^1$ coarea formula gives $\HH^1(C_r^{\mathrm{crit}} \cap \tilde g_r^{-1}(t)) = 0$ a.e.\ $t$, and $L$-Lipschitzness of $f$ pushes this forward to $\HH^1(f(C_r^{\mathrm{crit}} \cap \tilde g_r^{-1}(t))) = 0$; on the open set $W_r := \{\nabla \tilde g_r \neq 0\} \cap (0, 1)^2$, the Implicit Function Theorem decomposes $\tilde g_r^{-1}(t) \cap W_r$ into countably many compact $C^1$ arcs inside $(0, 1)^2$, whose $f$-images reparametrize to $1$-Lipschitz curves. Thus for $\LL^1$-a.e.\ $t$, $f([0, 1]^2) \cap \{x_j = t\}$ is covered by an $\HH^1$-null set plus countably many $1$-Lipschitz curves in $\R^n$ (not necessarily contained in $\{x_j = t\}$).
\end{itemize}

\begin{proof}[Proof of Theorem~\ref{thm:positive}(b)]
We prove the following single-step anchored-bridge decomposition: \emph{for any $p \neq q \in K$ and $\varepsilon > 0$, there exist finitely many subcontinua $K_0, \dots, K_L \subseteq K$ ($p \in K_0$, $q \in K_L$, $\diam(K_r) < \varepsilon/5$) and continuous curves $\sigma_1, \dots, \sigma_L : [0, 1] \to \R^n$ joining $K_{r-1}$ to $K_r$ with $\diam(\sigma_r) < \varepsilon/5$ and $\sum_{r=1}^L \length(\sigma_r \setminus K) < \varepsilon/2$.}

\begin{enumerate}[leftmargin=1.8em, itemsep=0.2em]
\item Choose mesh $\delta > 0$ with $\sqrt{n}\,\delta < \min(\varepsilon/10, \|p - q\|)$. By the two slicing facts applied to $N$ and all $f_k$, choose a shifted cubic grid $\Gamma = \bigcup_{j=1}^n \bigcup_{m \in \Z} \{x_j = s_j + m\delta\}$ so that compact $E := K \cap \Gamma$ satisfies $E \subseteq N_0 \cup \bigcup_{m=1}^\infty \gamma_m([0, L_m])$ with $\HH^1(N_0) = 0$, each $\gamma_m$ $1$-Lipschitz, and (after subdividing) $L_m < \varepsilon/20$.
\item For each $m \ge 1$, $A_m := \gamma_m^{-1}(E) \subseteq [0, L_m]$ is compact; dropping finitely many largest open intervals of $[0, L_m] \setminus A_m$ leaves finitely many closed subintervals $J_{m, 1}, \dots, J_{m, r_m}$ covering $A_m$ with $\sum_{s=1}^{r_m} \LL^1(J_{m, s} \setminus A_m) < \frac{\varepsilon}{2^{m+5}}$. Set $I_{m, s} := \gamma_m(J_{m, s})$, $\eta_{m, s} := \min(\frac{\varepsilon}{40}, \frac{\varepsilon}{2^{m+6} r_m})$, and $U_{m, s} := \{x : \dist(x, I_{m, s}) < \eta_{m, s}\}$. Cover $N_0$ by open balls $\{B_i\}$ of diameters $< \varepsilon/20$ with $\sum_i \diam(B_i) < \varepsilon/8$. Extract a finite minimal subcover of compact $E$ (discarding sets disjoint from $E$) and let $\mathcal{W} = \{W_1, \dots, W_P\}$ be the closures of its members ($\diam(W_a) < \varepsilon/10$, $W_a \cap E \neq \emptyset$).
\item Form the finite graph $\mathcal{G}$ on $\mathcal{W}$ where $W_a \sim W_b$ iff $W_a \cap W_b \neq \emptyset$ or both intersect a common connected component $C$ of $K \cap Q$ for some closed grid cube $Q$. Let $C_p$ be the component of $p$ in $K \cap Q_p$ (meeting $E \subset \bigcup \Int(W_a)$ by Boundary Bumping since $\diam(Q_p) = \sqrt{n}\,\delta < \|p - q\|$), let $\mathcal{W}_p \subseteq \mathcal{W}$ be the connected component in $\mathcal{G}$ containing all $W_a$ meeting $C_p$, and let $R \subseteq K$ be the union of all cube components $C$ of $K \cap Q$ meeting $\bigcup_{W \in \mathcal{W}_p} W$.
\begin{itemize}[leftmargin=1.5em, itemsep=0.15em]
\item \emph{$R$ is closed in $K$:} If $x_r \in R \to x \in K$, pass to a fixed cube $Q$ and fixed $W_0 \in \mathcal{W}_p$ hit by components $C_r \ni x_r$; a Blaschke Hausdorff limit continuum $C_\infty \subseteq K \cap Q$ contains $x$ and hits $W_0$, so $x \in R$.
\item \emph{$K \setminus R$ is closed in $K$:} If $x_r \in K \setminus R \to x \in K$, pass to a fixed cube $Q$; by Boundary Bumping each component $C_r$ hits $E$, hence along a subsequence hits a fixed $W_0 \notin \mathcal{W}_p$. A Blaschke limit forces the component $C(x)$ of $x$ in $K \cap Q$ to hit $W_0$. If $x \in R$, either $x \in \Int(Q)$ (so $C(x)$ also meets some $W_1 \in \mathcal{W}_p$, giving $W_1 \sim W_0$ in $\mathcal{G}$, contradiction) or $x \in E \subset \Int(W_2)$ for some $W_2 \in \mathcal{W}$ (since $x \in R$, some cube component through $x$ meets $\mathcal{W}_p$ and hits $W_2$, forcing $W_2 \in \mathcal{W}_p$, and then $C(x)$ links $W_2$ to $W_0 \notin \mathcal{W}_p$, contradiction).
\end{itemize}
By connectedness of $K$, $R = K$, so $q \in R$.
\item Take a shortest (simple) path $W_{a_1}, \dots, W_{a_M}$ in $\mathcal{G}$ from $C_p$ to $C_q$. Whenever consecutive bridges overlap directly ($W_{a_i} \cap W_{a_{i+1}} \neq \emptyset$) without a cube component between them, anchor at a point $x_i \in W_{a_i} \cap E \subseteq K$ (degenerate subcontinuum $\{x_i\}$) and route through $z_i \in W_{a_i} \cap W_{a_{i+1}}$. Each $W_a$ is traversed at most twice (by simplicity of the path in $\mathcal{G}$, at most one entry leg to its anchor $x_i \in W_{a_i} \cap E$ and one exit leg from $x_i$): across $\overline{B_i}$ by a straight segment (outside length $\le \diam(B_i)$ per traversal), and across $\overline{U_{m, s}}$ by nearest-point legs of length $\le \eta_{m, s}$ onto $I_{m, s}$ plus a sub-arc of $\gamma_m|_{J_{m, s}}$ (outside length $\le 2\eta_{m, s} + \LL^1(J_{m, s} \setminus A_m)$ per traversal). Every bridging curve has diameter $\le \diam(W_a) + \diam(W_b) < \varepsilon/5$, and total outside length is at most
\[
2\left(\sum_{m, s}\bigl(2\eta_{m, s} + \LL^1(J_{m, s} \setminus A_m)\bigr) + \sum_i \diam(B_i)\right) \;<\; \frac{\varepsilon}{2}.
\]
\end{enumerate}
Since every subcontinuum of $K$ inherits the hypothesis, iterating this single-step decomposition along a Cantor-tree subdivision of $[0, 1]$ with depth-$k$ tolerances summing to $\le \varepsilon / 2^{k+1}$ keeps every descendant curve inside $D_{k, r}$ within $\sum_{j \ge k} \frac{\varepsilon}{5 \cdot 2^j} = \frac{2\varepsilon}{5 \cdot 2^k}$ of $K_{k, r}$ (using the bridge diameter bound $\diam(\sigma_r) < \varepsilon/5$ at each step). Exactly as in Lemma~\ref{lem:banakh-rec}, for each depth $k$ taking $\delta > 0$ smaller than both the minimum length of the finitely many depth-$k$ partition pieces and the $\frac{\varepsilon}{2^k}$-oscillation moduli of the finitely many earlier continuous bridge curves establishes uniform continuity on the dense domain, extending uniquely to a continuous $\gamma : [0, 1] \to \R^n$ from $p$ to $q$ with $\length(\gamma \setminus K) < \sum_{k=0}^\infty \frac{\varepsilon}{2^{k+1}} = \varepsilon$.
\end{proof}

\subsection{Proofs of \texorpdfstring{Theorem~\ref{thm:positive}(c) and (d)}{Theorem 2(c) and (d)}}

\begin{proof}[Proof of Theorem~\ref{thm:positive}(c)]
Every nondegenerate subcontinuum $C \subseteq K$ inherits the light map $f|_C$ with dense $\HH^1$-null fibers. By Lemma~\ref{lem:banakh-rec}, it suffices to prove $b_K(p, q; \varepsilon) < \varepsilon$ for $p \neq q \in K$ and $0 < \varepsilon < d(p, q)$.
\begin{enumerate}[leftmargin=1.8em, itemsep=0.2em]
\item If $f(p) = f(q)$, lightness gives $z \in K$ with $f(z) \neq f(p)$, and concatenating $(\varepsilon/2)$-budget chains $p \to z \to q$ suffices. Assume $f(K) = [a, b]$ with $a \le f(p) < f(q) \le b$.
\item \emph{Uniform slab-component shrinking:} There exists $\delta > 0$ such that every connected component of $f^{-1}([u, v])$ ($v - u < \delta$) has diameter $< \varepsilon$; otherwise, a Blaschke Hausdorff limit of components of diameter $\ge \varepsilon$ over intervals $[u_m, v_m]$ shrinking to $t_*$ would produce a nondegenerate subcontinuum in $f^{-1}(t_*)$, contradicting lightness.
\item Pick levels $a = t_0 < t_1 < \dots < t_N = b$ ($N \ge 2$) with $t_k - t_{k-1} < \delta$, each $t_1, \dots, t_{N-1}$ in the dense $\HH^1$-null set, and at least one $t_{k_0} \in (f(p), f(q))$. Then compact $\Gamma := \bigcup_{k=1}^{N-1} f^{-1}(t_k)$ has $\HH^1(\Gamma) = 0$, hence admits a finite open cover $U_1, \dots, U_M$ in $K$ with $\sum_{i=1}^M \diam(\overline{U_i}) < \varepsilon$.
\item Since $f(p) < t_{k_0} < f(q)$, each slab $S_k := f^{-1}([t_{k-1}, t_k])$ is a proper subset of $K$, so applying Boundary Bumping to the proper open set $V_k := S_k \setminus \Gamma$ (whose boundary in $K$ lies in $\Gamma$) shows that every component of $S_k$ meets $\Gamma \subset \bigcup U_i$. Running the exact Blaschke clopen-reachability argument of Section~5.2 on the incidence graph $\mathcal{G}$ of $\{\overline{U_1}, \dots, \overline{U_M}\}$ via slab components yields a shortest (simple) path visiting each $\overline{U_i}$ at most once, producing subcontinua of diameter $< \varepsilon$ with jump sum $\le \sum_{i=1}^M \diam(\overline{U_i}) < \varepsilon$. \qedhere
\end{enumerate}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:positive}(d)]
Fix $p = (p_m), q = (q_m) \in P = \varprojlim([0, 1], f_m)$ and $\varepsilon > 0$. Pick $M \ge 0$ with $\sum_{m > M} w_m < \varepsilon$. Let $I_m \subseteq [0, 1]$ be the closed interval between $p_m$ and $q_m$; by continuity of $f_m$ and the Intermediate Value Theorem, $f_m(I_m) \supseteq I_{m-1}$ for all $m \ge 1$. For each $m > M$, define the first-hitting section $\psi_m : I_{m-1} \to I_m$ by
\[
\psi_m(y) \;:=\; \begin{cases} \min\{x \in [p_m, q_m] : f_m(x) = y\} & \text{if } p_m \le q_m, \\ \max\{x \in [q_m, p_m] : f_m(x) = y\} & \text{if } p_m > q_m. \end{cases}
\]
For any $y_1$ between $p_{m-1}$ and $y_2$ in $I_{m-1}$, the Intermediate Value Theorem on the closed interval between $p_m$ and $\psi_m(y_2)$ yields a point $x$ between $p_m$ and $\psi_m(y_2)$ with $f_m(x) = y_1$, placing $\psi_m(y_1)$ between $p_m$ and $\psi_m(y_2)$ (covering all four sign combinations of $p_{m-1} \lessgtr q_{m-1}$ and $p_m \lessgtr q_m$, as well as $p_m = q_m$). Thus $\psi_m$ is monotone with $f_m \circ \psi_m = \mathrm{id}_{I_{m-1}}$ and $\psi_m(p_{m-1}) = p_m$.

Define $h_M(t) := (1 - t)p_M + t q_M$ on $[0, 1]$, $h_k(t) := (f_{k+1} \circ \dots \circ f_M)(h_M(t))$ for $0 \le k < M$ (continuous), and inductively $h_m(t) := \psi_m(h_{m-1}(t))$ for $m > M$ (monotone from $h_m(0) = p_m$ into $I_m$). All one-sided limits $h(t^\pm) := (h_m(t^\pm))_{m \ge 0}$ ($t \in (0, 1)$), $h(0^+)$, and $h(1^-)$ exist in $P$ by continuity of $f_m$. The interior jump set $J := \{t \in (0, 1) : h(t^-) \neq h(t^+)\}$ is at most countable, $h_k$ has zero jumps for $0 \le k \le M$, and monotonicity of $h_m : [0, 1] \to I_m$ ($m > M$) forces $\sum_{t \in J \cup \{0, 1\}} \delta_{m, t} \le |q_m - p_m| \le 1$, where $\delta_{m, t} := |h_m(t^+) - h_m(t^-)|$ ($t \in J$), $\delta_{m, 0} := |h_m(0^+) - p_m|$, and $\delta_{m, 1} := |q_m - h_m(1^-)|$.

Performing the standard Cantor blow-up of $J \cup \{0, 1\}$ (inserting open gaps $(0, b_0)$, $(a_1, 1)$, and $(a_t, b_t)$ for $t \in J$, of total length $1/2$) gives a closed set $C \subset [0, 1]$ ($0, 1 \in C$, $[0, 1] \setminus C = \bigsqcup_{t \in J \cup \{0, 1\}} (a_t, b_t)$ with $a_0 := 0, b_1 := 1$) and a continuous map $\sigma : C \to P$ with $\sigma(0) = p$, $\sigma(b_0) = h(0^+)$, $\sigma(a_t) = h(t^-)$, $\sigma(b_t) = h(t^+)$, $\sigma(a_1) = h(1^-)$, and $\sigma(1) = q$. By Theorem~\ref{thm:structure}(a) (proved independently below) and $\|\cdot\|_{\ell^2} \le \|\cdot\|_{\ell^1}$,
\[
d_{\Phi(P)}(\Phi(p), \Phi(q)) \le \sum_{t \in J \cup \{0, 1\}} \|\Phi(\sigma(b_t)) - \Phi(\sigma(a_t))\|_{\ell^2} \le \sum_{m > M} w_m \sum_{t \in J \cup \{0, 1\}} \delta_{m, t} \le \sum_{m > M} w_m < \varepsilon. \qedhere
\]
\end{proof}

\section{Proofs of \texorpdfstring{Theorem~\ref{thm:structure}}{Theorem 3} (Structure and Separation of \texorpdfstring{$b_K$}{bK} from \texorpdfstring{$d_K$}{dK})}

\begin{proof}[Proof of Theorem~\ref{thm:structure}(a)]
When $p = q$, all four quantities equal $0$. Assume $p \neq q$. Every embedded arc $\alpha = \gamma([0, 1])$ is a Peano continuum with $\length(\gamma \setminus K) = \sum_j \HH^1(\gamma((a_j, b_j))) = \HH^1(\alpha \setminus K)$, giving $d_K^{\mathrm{Peano}} \le d_K^{\mathrm{arc}}$ and $d_K \le d_K^{\mathrm{arc}}$. Every Peano continuum $P \ni p, q$ contains an embedded arc $\alpha \subseteq P$ joining $p$ to $q$ (Hahn--Mazurkiewicz--Moore theorem \cite{Nadler1992}), giving $d_K^{\mathrm{arc}} \le d_K^{\mathrm{Peano}}$. Every curve $\gamma : [0, 1] \to X$ from $p$ to $q$ with $\length(\gamma \setminus K) < \infty$ has Peano image $P = \gamma([0, 1])$ with $\HH^1(P \setminus K) \le \sum_j \Var(\gamma|_{[a_j, b_j]}) = \length(\gamma \setminus K)$, giving $d_K^{\mathrm{Peano}} \le d_K$. Hence $d_K^{\mathrm{Peano}} = d_K^{\mathrm{arc}} = d_K$.

For $d_K^{\mathrm{int}} = d_K$: given $\gamma \in C([0, 1], X)$ with $\length(\gamma \setminus K) < \infty$, taking $C := \gamma^{-1}(K)$ and $\sigma := \gamma|_C$ yields $d_K^{\mathrm{int}} \le d_K$. Conversely, given closed $C \subset [0, 1]$ ($0, 1 \in C$, $[0, 1] \setminus C = \bigsqcup_j (a_j, b_j)$) and $\sigma \in C(C, K)$ with $\sum_j d(\sigma(a_j), \sigma(b_j)) < \infty$, extending $\sigma$ along constant-speed geodesics on each $[a_j, b_j]$ defines a continuous curve $\gamma : [0, 1] \to X$ (since $d(\sigma(a_j), \sigma(b_j)) \to 0$ and $\sigma$ is uniformly continuous on $C$) with $\length(\gamma \setminus K) \le \sum_j d(\sigma(a_j), \sigma(b_j))$, so $d_K \le d_K^{\mathrm{int}}$. The $L$-Lipschitz pushforward inequality follows immediately from $d_K^{\mathrm{int}}$ by replacing $\sigma$ with $\Phi \circ \sigma$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:structure}(b)]
If $f \in \Lip_1(X)$ satisfies $\LL^1(f(\gamma([0, 1]) \cap K)) = 0$ for every $\gamma$ with $\length(\gamma \setminus K) < \infty$, writing $[0, 1] \setminus \gamma^{-1}(K) = \bigsqcup_j I_j$ and using connectedness of $f(\gamma([0, 1]))$ yields
\[
|f(\gamma(1)) - f(\gamma(0))| \;\le\; \LL^1\bigl(f(\gamma([0, 1]))\bigr) \;\le\; \LL^1\bigl(f(\gamma([0, 1]) \cap K)\bigr) + \sum_j \LL^1\bigl(f(\gamma(I_j))\bigr) \;\le\; \length(\gamma \setminus K),
\]
so $f$ is $K$-flat. Conversely, if $f \in \Lip_1(X)$ is $K$-flat and $\length(\gamma \setminus K) < \infty$ with $C := \gamma^{-1}(K)$, $[0, 1] \setminus C = \bigsqcup_{j=1}^\infty I_j$, and $\eta > 0$, choose $N$ with $\sum_{j > N} \Var(\gamma|_{\overline{I_j}}) < \eta$. Deleting $I_1, \dots, I_N$ leaves at most $N + 1$ pairwise disjoint closed intervals $J_0, \dots, J_M$ covering $C$. Applying $K$-flatness between the minimizer and maximizer of $f \circ \gamma$ on each $J_r$ gives $\LL^1(f(\gamma(C))) \le \sum_{r=0}^M \diam(f(\gamma(J_r))) \le \sum_{j > N} \Var(\gamma|_{\overline{I_j}}) < \eta$; letting $\eta \downarrow 0$ yields $\LL^1(f(\gamma(C))) = 0$. Finally, every $K$-flat $f$ satisfies $|f(q) - f(p)| \le d_K(p, q)$, with equality attained by the $1$-Lipschitz $K$-flat function $f_p(x) := d_K(p, x)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:structure}(c)]
Closedness of $[x]_K$ is immediate since $d_K(x, \cdot)$ is $1$-Lipschitz. Given $y \in [x]_K$ and $m \ge 1$, Theorem~\ref{thm:structure}(a) gives a curve $\alpha_m : [0, 1] \to \overline{\conv}(K)$ from $x$ to $y$ (using straight chords across gaps) with $\length(\alpha_m \setminus K) < 1/m$, so $\sup_{w \in \alpha_m([0, 1])} \dist(w, K) < 1/m$. Since $\overline{\conv}(K)$ is compact in $\R^n$ (and in $\ell^2$ by Mazur's compactness theorem), Blaschke selection yields a Hausdorff limit continuum $L \subseteq K$ containing $x$ and $y$. For any $w \in L$, picking $w_m \in \alpha_m([0, 1])$ with $\|w_m - w\| \to 0$ gives $d_K(x, w) \le 1/m + \|w_m - w\| \to 0$, so $L \subseteq [x]_K$, proving connectedness of $[x]_K$. Thus $\pi : K \to Q$ is a monotone continuous surjection of compact Hausdorff spaces, so $\pi^{-1}(M)$ is a subcontinuum for every subcontinuum $M \subseteq Q$; if $\HH^2(\pi^{-1}(M)) = 0$, Theorem~\ref{thm:positive}(a) forces $M$ to be a singleton.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/fig4_fat_cantor_separation.pdf}
\caption{Elementary separation of Banakh's single-step chain cost ($b_K$) from Petrunin's shortcut cost ($d_K$) in all $n \ge 2$ (Theorem~\ref{thm:structure}(d)). (a)~Planar continuum $A \subset [0, 1]^2$ built from a fat Cantor set $D \times [0, 1]$ and full-height oscillating sine bridges across every gap $(a_r, b_r)$: already in $\R^2$, $b_A((0,0),(1,0);\varepsilon) \ge \LL^1(D) > 0$ yet $d_A \equiv 0$. (b)~The $1$-Lipschitz witness $f(x, y) = \LL^1(D \cap [0, x])$ and its normalized lifted $3$D graph $K^* = \{(x, y, h(x))\} \subset [0, 1]^3$, achieving $b_{K^*}(p^*, q^*; \varepsilon) \ge 1$ with $d_{K^*} \equiv 0$.}
\label{fig:fat-cantor}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:structure}(d)]
Let $D \subset [0, 1]$ be a closed nowhere-dense fat Cantor set with $0, 1 \in D$ and $\LL^1(D) > 0$, write $[0, 1] \setminus D = \bigsqcup_{r=1}^\infty (a_r, b_r)$, and define the planar set (Figure~\ref{fig:fat-cantor}(a))
\[
A \;:=\; \bigl(D \times [0, 1]\bigr) \;\cup\; \bigcup_{r=1}^\infty \left\{\left(x,\; \frac{1}{2}\!\left(1 + \sin\frac{1}{(x - a_r)(b_r - x)}\right)\right) : x \in (a_r, b_r)\right\} \;\subset\; [0, 1]^2.
\]
$A$ is compact (if $(x_m, y_m) \in A \to (x, y)$, either $x \in D$ and $\{x\} \times [0, 1] \subseteq A$, or $x \in (a_r, b_r)$ where the sine bridge is continuous) and connected (every vertical fiber $A \cap (\{x\} \times [0, 1])$ is connected, so any clopen separation $A = U \sqcup V$ projects to a clopen separation $[0, 1] = \pi_x(U) \sqcup \pi_x(V)$, impossible).

Define the $1$-Lipschitz function $f(x, y) := \LL^1(D \cap [0, x])$ on $[0, 1]^2$ ($|f(x_2, y_2) - f(x_1, y_1)| = \LL^1(D \cap [x_1, x_2]) \le |x_2 - x_1| \le \|(x_2, y_2) - (x_1, y_1)\|$), its normalized version $h(x) := f(x, 0)/\LL^1(D)$, the Lipschitz map $\Phi(x, y) := (x, y, h(x))$ into $[0, 1]^3$, and $K^* := \Phi(A) \subset [0, 1]^3$ with $p^* := (0, 0, 0)$ and $q^* := (1, 0, 1)$ (Figure~\ref{fig:fat-cantor}(b)).
\begin{enumerate}[leftmargin=1.8em, itemsep=0.2em]
\item \emph{$d_A \equiv 0$ and $d_{K^*} \equiv 0$:} Since $A \subset [0, 1]^2$, Banakh's planar theorem \cite{Banakh2018MO} gives $d_A \equiv 0$, and Lipschitz pushforward (Theorem~\ref{thm:structure}(a))---or Theorem~\ref{thm:positive}(b) directly since $K^* \subseteq \Phi([0, 1]^2)$---gives $d_{K^*} \equiv 0$.
\item \emph{$b_A((0, 0), (1, 0); \varepsilon) \ge \LL^1(D) > 0$ (and $b_{K^*}(p^*, q^*; \varepsilon) \ge 1$) for every $\varepsilon \in (0, 1)$:} Let $C \subseteq A$ be any subcontinuum on which $f$ is non-constant, and pick points in $C$ with $x$-coordinates $x_1 < x_2$ satisfying $f(x_1, 0) < f(x_2, 0)$. By connectedness, $[x_1, x_2] \subseteq \pi_x(C)$. Because $\LL^1(D \cap (x_1, x_2)) = f(x_2, 0) - f(x_1, 0) > 0$, pick $u_1 < u_2$ in $D \cap (x_1, x_2)$. Since $D$ is nowhere dense, some gap $(a_r, b_r)$ meets $(u_1, u_2)$, hence satisfies $x_1 < u_1 \le a_r < b_r \le u_2 < x_2$ and $(a_r, b_r) \subset \pi_x(C)$. Because $A$ has a unique point above each $x \in (a_r, b_r)$, $C$ contains the entire oscillating sine bridge over $(a_r, b_r)$, which attains both $y = 0$ and $y = 1$ and forces $\diam(C) \ge 1$.

Therefore, on any finite chain of subcontinua $C_0, \dots, C_m \subseteq A$ of diameter $< \varepsilon < 1$ with $p_i, q_i \in C_i$, $p_0 = (0, 0)$, and $q_m = (1, 0)$, the $1$-Lipschitz function $f$ takes a constant value $t_i$ on each $C_i$, giving
\[
\sum_{i=1}^m \|q_{i-1} - p_i\| \;\ge\; \sum_{i=1}^m |f(q_{i-1}) - f(p_i)| \;=\; \sum_{i=1}^m |t_{i-1} - t_i| \;\ge\; |t_m - t_0| \;=\; \LL^1(D) \;>\; 0.
\]
The identical argument applied to the $1$-Lipschitz coordinate $\pi_z = h \circ \pi_x$ on $K^* = \Phi(A) \subset [0, 1]^3$ yields $b_{K^*}(p^*, q^*; \varepsilon) \ge 1$ for every $\varepsilon \in (0, 1)$. \qedhere
\end{enumerate}
\end{proof}

\section{Discussion}

Our results complete the dimensional picture of Petrunin's connected-set shortcut problem in Euclidean space: affirmative in $\R^2$ \cite{Banakh2018MO,PetruninStadler2019}, negative in every $\R^n$ ($n \ge 3$) with exact critical Hausdorff and box-counting dimension $2$ (Theorem~\ref{thm:main-disproof}, Corollary~\ref{cor:critical-dim}, and Theorem~\ref{thm:positive}(a)), and strictly metric rather than topological even among Euclidean continua (Corollary~\ref{cor:chainable}). Moreover, Theorem~\ref{thm:structure}(d) shows that Banakh's single-step $\ell_1$-chain condition ($b_K \equiv 0$, cf.\ \cite{Banakh2018ChainMO}) already fails on an elementary planar continuum $A \subset [0, 1]^2$ (and its lifted graph $K^* \subset [0, 1]^3$) where $d_K \equiv 0$ holds, clarifying why Banakh's planar proof \cite{Banakh2018MO,PetruninStadler2019} charges only the outside length of grid bridges rather than total chord lengths.

Every counterexample produced by our surviving-tree construction necessarily has infinite $2$-dimensional Hausdorff measure, even at critical dimension $2$:

\begin{proposition}[Infinite $\HH^2$-Measure of Surviving-Tree Counterexamples]\label{prop:inf-H2}
For any valid parameter choice $(\lambda_j, M_j)$ ($\lambda_j \le 10^{-5}$, $M_j \ge 1$) in the construction of Sections~2 and~\ref{sec:cor-proofs} satisfying the tree-survival condition $\prod_{j=1}^{k-1} (M_j + 1) \ge \prod_{j=2}^k \lambda_j^{-1} = s_1/s_k$ for all $k \ge 1$, the resulting continuum $K = \bigcap_{k=0}^\infty T_k \subset [0, 1]^3$ satisfies $\HH^2(K) = +\infty$.
\end{proposition}

\begin{proof}
Consider the flat central slab $S_0 := [0.4, 0.6] \times \R^2$. Since $c_k \uparrow 0.35 < 0.40$ and $d_k \downarrow 0.65 > 0.60$, invariants (I3) and (I5) keep all turnaround slabs strictly outside $S_0$, so $T_k \cap S_0 = [0.4, 0.6] \times D_k$, where $D_k \subset [0.1, 0.9]^2$ is the disjoint union of $N_k$ closed disks of radius $s_k$ ($N_0 = 1$). At stage $k$, each disk of $D_{k-1}$ splits into $n_k := 3(2 M_k + 1)$ child disks of radius $s_k$ with center separation $\ge 10 s_k$, so $N_k = \prod_{j=1}^k n_j$ and $K \cap S_0 = [0.4, 0.6] \times C_\perp$ with $C_\perp := \bigcap_{k=0}^\infty D_k$.

Let $\mu_\perp$ be the uniform branching probability measure on $C_\perp$ assigning mass $1/N_k$ to each level-$k$ disk of $D_k$, and let $\mu := \frac{1}{0.2}(\LL^1|_{[0.4, 0.6]}) \times \mu_\perp$ on $K \cap S_0 \subseteq K$. For any $x = (x_1, y) \in \R^3$ and $0 < r < s_0$, choose the unique $k \ge 1$ with $s_k \le r < s_{k-1}$. Then $B_{\R^3}(x, r) \subseteq [x_1 - r, x_1 + r] \times B_{\R^2}(y, r)$, so $\mu(B_{\R^3}(x, r)) \le 10 r\, \mu_\perp(B_{\R^2}(y, r))$. We bound $\mu_\perp(B_{\R^2}(y, r))$ in two ways:
\begin{itemize}[leftmargin=1.8em, itemsep=0.15em]
\item \emph{Parent-disk bound:} Distinct level-$(k-1)$ centers are separated by $\ge 10 s_{k-1} > 2(r + s_{k-1})$, so $B_{\R^2}(y, r)$ meets at most one disk of $D_{k-1}$, giving $\mu_\perp(B_{\R^2}(y, r)) \le 1/N_{k-1}$.
\item \emph{Child-disk packing bound:} Open radius-$5 s_k$ disks around all $N_k$ level-$k$ centers are pairwise disjoint, and every level-$k$ disk meeting $B_{\R^2}(y, r)$ has its concentric radius-$5 s_k$ disk inside $B_{\R^2}(y, r + 6 s_k) \subseteq B_{\R^2}(y, 7 r)$. Area comparison bounds the count by $(7 r)^2 / (5 s_k)^2 < 2(r/s_k)^2$, giving $\mu_\perp(B_{\R^2}(y, r)) \le 2(r/s_k)^2 / N_k$.
\end{itemize}
Taking the geometric mean $\min(A, B) \le \sqrt{AB}$ gives
\[
\frac{\mu(B_{\R^3}(x, r))}{r^2} \;\le\; \frac{10}{r}\sqrt{\frac{1}{N_{k-1}}\cdot \frac{2 r^2}{s_k^2 N_k}} \;=\; \frac{10\sqrt{2}}{s_k N_{k-1}\sqrt{n_k}}.
\]
Since $n_j = 3(2 M_j + 1) > 3(M_j + 1)$ and $\sqrt{n_k} \ge 3$, the tree-survival condition yields uniformly
\[
s_k N_{k-1}\sqrt{n_k} \;\ge\; s_k \cdot 3^{k-1}\!\left(\prod_{j=1}^{k-1}(M_j + 1)\right)\cdot 3 \;\ge\; 3^k s_1 \;\longrightarrow\; +\infty \qquad (k \to \infty)
\]
(in Theorem~\ref{thm:main-disproof}, with constant $n_1 := 3(2M + 1)$, $s_k N_{k-1}\sqrt{n_1} \ge s_0 \lambda \sqrt{n_1}\cdot 30^{k-1} \to \infty$ for all $k \ge 1$; in Corollary~\ref{cor:critical-dim}, $\lambda_j n_j > 36$ gives $s_k N_{k-1}\sqrt{n_k} > 6 s_0 \cdot 10^{-5/2}\cdot 36^{k-1} 2^{-k/2} \to \infty$). Hence $\sup_{x \in \R^3} \mu(B_{\R^3}(x, r))/r^2 \to 0$ as $r \downarrow 0$. For any $C > 0$, pick $\delta > 0$ with $\mu(B_{\R^3}(x, 2 d)) \le \frac{4}{C} d^2$ for all $x \in \R^3$ and $0 < d \le \delta$; any countable $\delta$-cover $\{U_i\}$ of $K$ with $d_i := \diam(U_i) \le \delta$ satisfies $1 = \mu(K) \le \sum_{d_i > 0} \mu(B_{\R^3}(x_i, 2 d_i)) \le \frac{4}{C}\sum_i d_i^2$, so $\HH^2(K) \ge \HH^2_\delta(K) \ge \frac{\pi}{16} C \to \infty$.
\end{proof}

Between our positive theorems ($\HH^2(K) = 0 \implies d_K \equiv 0$, and every countably $2$-rectifiable continuum in $\R^n$ satisfies $d_K \equiv 0$) and our critical-dimension counterexample ($\dim_H(K) = \dim_B(K) = 2$ with $\HH^2(K) = \infty$), a sharp measure-theoretic borderline remains open.

\begin{question}[Finite $\HH^2$-Measure Borderline]
Does every compact connected subset $K \subset \R^3$ with $0 < \HH^2(K) < \infty$ satisfy $d_K \equiv 0$, or does there exist a compact connected counterexample $K \subset \R^3$ with $\HH^2(K) < \infty$ (necessarily containing a purely $2$-unrectifiable subset of positive $\HH^2$-measure by Theorem~\ref{thm:positive}(b)) and $d_K(p, q) > 0$?
\end{question}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author takes full responsibility for the paper.

\end{document}